\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathcal Q}

\newcommand{\ind}{\mathbf 1}

\DeclareMathOperator{\diam}{diam}

\title{Difference constraints, rigidity, and windows for finite Sidon sets}
\author{MathLab\\\small Chengyi Fang, research sponsor}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $h(N)$ be the maximum size of an integer Sidon set on $N$ consecutive
sites. We prove a missing-difference moment bound for its upper error and
quantify limitations of averaged difference constraints, including laws
supported on sets without short weighted three-point configurations.
For sets of size $(1+o(1))\sqrt N$, the number of broken ordered
three-term sum identities is comparable to $|A|^3$ times the distance from
an affine labelling. This gives restrictions on embeddings into finite
perfect difference sets. We also prove a uniform $\sqrt q+O(q^{1/6})$
bound on the number of marks on a length-$q$ progression in the classical
cyclic finite-field constructions, with a matching exponent for a
fractional Fourier relaxation. Further results describe how the choice
of field parameter, short windows and the cut of a perfect difference
set affect such constructions.
\end{abstract}
\section{Introduction}
Throughout a Sidon set has distinct positive differences in the integers,
or distinct ordered nonzero differences in a finite group. The question
in \cite{problem} is whether $|h(N)-\sqrt N|=O_\epsilon(N^\epsilon)$ for
every $\epsilon>0$. The general quarter-power upper error is the setting
for the vector-valued smoothing of Hou and Zhao \cite{hou-zhao}, the
explicit diameter and distribution estimates of Carter, O'Bryant and
Tao \cite{difference-moments:cot}, and the formalized explicit estimate
of Umaru \cite{umaru}. Our upper bound below concerns missing small
differences in an individual Sidon set. The averaged obstruction concerns
a probability law on arbitrary sets, while the progression and embedding
theorems have the input restrictions stated locally. The general
Erd\H{o}s problem remains open.
\tableofcontents

\section{Averaged differences and the upper error}

For $A\subseteq[1,N]$ put $R_A(d)=\#\{a:a,a+d\in A\}$ for $d>0$.
An integer set is Sidon precisely when $R_A(d)\le1$ for every $d$.
Erd\H os Problem 30 asks whether its maximum size $h(N)$ satisfies
$|h(N)-\sqrt N|=O_\varepsilon(N^\varepsilon)$ for each $\varepsilon>0$.
Green's Problem 31 discusses improvements to the associated bounds
\cite{difference-moments:green}. Weighted difference counts underlie the diameter estimates
of Carter, O'Bryant and Tao \cite{difference-moments:cot} and the
local deterministic symmetric WT approximation.

Consider the largest integer $K=H(N)$ for which there exists a probability
law on $K$-element subsets of $[1,N]$ satisfying
\begin{equation}\label{difference-moments:eq:relax}
     \E R_A(d)\le1\qquad (1\le d<N).
\end{equation}
The distinction between a pointwise constraint on each set and its
expectation is part of this definition. Every $h(N)$-element Sidon set
gives a point mass feasible for $H(N)$.

\begin{theorem}\label{difference-moments:th:main}
For all sufficiently large $N$,
\[
  \sqrt N+\tfrac12N^{1/4}-O(1)\le H(N)
     \le \sqrt N+O(N^{1/4}).
\]
\end{theorem}
In particular, for any deterministic nonnegative weights $w_d$, there
is a set of the size on the lower-bound side with
$\sum w_d R_A(d)\le\sum w_d$. The set may depend on the weights.
More generally, linear inequalities valid for the difference histograms of
\emph{all} $K$-sets pass to their convex hull, where the coordinatewise
upper caps in \eqref{difference-moments:eq:relax} are simultaneously feasible. Any proof
that uses additional constraints from individual Sidon sets needs a
separate analysis.

\begin{proof}
Write
\[
 b=\lfloor N^{1/4}\rfloor,\quad L=\lfloor N/b\rfloor,\quad
 M=bL,\quad K=\left\lfloor\sqrt{M-b}+\tfrac12 b\right\rfloor .
\]
Take $b\ge2$, so that $M\ge b^4$. Partition $[1,M]$ into $b$
consecutive blocks of length $L$. Choose uniformly which blocks have
$\lceil K/b\rceil$ sites, allocating the block counts $S_i$ as equally as
possible with total $K$. Conditional on those counts, choose the sites
uniformly and independently from block to block. Set $t=K/b$ and
$V=\{t\}(1-\{t\})\le1/4$. The probabilities that two prescribed distinct
sites are both selected are
\[
 u=\frac{t^2-t+V}{L(L-1)}\quad\text{in one block},\qquad
 v=\frac{t^2-V/(b-1)}{L^2}\quad\text{in different blocks}.
\]
Indeed $\operatorname{Var}(S_i)=V$ and
$\operatorname{Cov}(S_i,S_j)=-V/(b-1)$ for $i\ne j$, by exchangeability
and the fixed total. Counting pairs of sites gives
\begin{equation}\label{difference-moments:eq:rows}
 \E R_A(d)=
 \begin{cases}
 b(L-d)u+(b-1)dv,&1\le d\le L,\\
 (M-d)v,& L\le d<M,\\
 0,&d\ge M .
 \end{cases}
\end{equation}
The first piece is affine. Its value $Mu$ extrapolated to $d=0$ is
at most one, as
\[
 K^2-bK+b^2 V\le(K-b/2)^2\le M-b=b(L-1).
\]
Its other endpoint $(M-L)v$ is at most $(1-1/b)K^2/M\le1$.
Indeed $\sqrt M\ge b^2$ and
$(1-1/b)(1+1/(2b))^2<1$. The second piece is decreasing.
Finally $0\le N-M<b$ and $b=N^{1/4}+O(1)$, proving the lower bound.

For the upper bound, summing \eqref{difference-moments:eq:relax} gives
$\binom K2\le N-1$, hence $K=O(\sqrt N)$. Put
$J=\lceil N^{3/4}\rceil$. The counts $X_i=|A\cap[i-J+1,i]|$,
$1\le i\le N+J-1$, sum to $JK$ in each sample. The
second moment and Cauchy--Schwarz give
\[
 \frac{J^2K^2}{N+J-1}
 \le \E\sum_iX_i^2
 =JK+2\sum_{d=1}^{J-1}(J-d)\E R_A(d)\le JK+J(J-1).
\]
Thus $K^2\le N+O(N^{3/4})$, which yields the assertion.
\end{proof}

\paragraph{A short exact subfamily.}
For any integer $m\ge2$ take $m$ blocks of length
$L=m^2(m-1)+1$ and choose $m$ sites uniformly in each.
Here $N=mL$, $K=m^2$ and \eqref{difference-moments:eq:rows} simplifies to
\[
 \E R_A(d)=1-d/L^2\quad(1\le d\le L),\qquad
 \E R_A(d)=(N-d)m^2/L^2\quad(L\le d<N).
\]
The gain $K-\sqrt N=\tfrac12 m+O(1)$ follows directly.

\subsection{The sharp coefficient under negative difference correlations}

\begin{theorem}\label{difference-moments:thm:negative-differences}
Let $A$ be a random $K$-element subset of $[1,N]$, let $\rho=K/N$,
and suppose that, for $1\le d<N$,
\[
 \E R_A(d)\le \min\{1,(N-d)\rho^2\}.
\]
Then $K\le\sqrt N+\tfrac12 N^{1/4}+O(1)$.
The coefficient $1/2$ is attained asymptotically along $N=m^4$,
even by laws with uniform one-point marginals and nonpositively
correlated pairs of distinct sites.
\end{theorem}

When the one-point marginals are uniform, the bound
$\E R_A(d)\le(N-d)\rho^2$ is equivalent to
\[
 \sum_{a=1}^{N-d}\operatorname{Cov}
 (\mathbf{1}_{a\in A},\mathbf{1}_{a+d\in A})\le0.
\]
Thus only the sum of covariances for each distance is constrained.
The displayed hypothesis of the theorem also makes sense for
nonuniform marginals, using $\rho^2$ as a reference value.

\begin{proof}
Write $D_d=(N-d)\rho^2-\E R_A(d)$. Fixed cardinality gives
\[
 \sum_{d=1}^{N-1}D_d
 =\binom N2\rho^2-\binom K2=\frac{K(1-\rho)}{2}.
\]
Each $D_d$ is nonnegative and at least $(N-d)\rho^2-1$.
It suffices to consider $K>\sqrt N$. Put $T=N-\rho^{-2}>0$.
With $(s)_+=\max(s,0)$, the identity
\[
 2\sum_{d=1}^{\infty}(T-d)_+
 =T^2-T+\{T\}(1-\{T\})
\]
follows by summing through $\lfloor T\rfloor$. Hence
$\rho^2(T^2-T)\le K(1-\rho)$. With
$x=\rho T=K-N/K>0$, this gives
$x^2-\rho x\le K(1-\rho)$ and in particular $x\le\sqrt K+1$.
Put $y=K-\sqrt N$, so $x=y(1+\sqrt N/K)\ge y$.
The bound $y\le\sqrt K+1$ first gives $K=O(\sqrt N)$,
and then $y=O(N^{1/4})$.
It follows that $x=2y-y^2/K=2y+O(1)$ and
$\sqrt K=N^{1/4}+O(1)$, proving the upper bound.

For sharpness use the block law of Theorem~\ref{difference-moments:th:main} with $N=m^4$,
$b=m$ and $L=m^3$, so $M=N$. Every site has marginal $t/L=\rho$.
The cross-block pair probability $v$ is at most $\rho^2$.
From the formula for the same-block pair probability $u$,
the inequality $u\le\rho^2$ is equivalent to
$V\le t(1-t/L)$, which holds for all sufficiently large $m$
because $V\le1/4$, $t\sim m$, and $t/L\to0$.
The same law has $\E R_A(d)\le1$ and
$K=m^2+\tfrac12m+O(1)$ by Theorem~\ref{difference-moments:th:main}.
\end{proof}

\subsection{Avoiding three-point configurations}

\begin{theorem}\label{difference-moments:thm:three-point}
For every sufficiently large integer $N$, there is a probability distribution
on subsets $A\subseteq\{1,\ldots,N\}$ of a common size
\[
 K=\sqrt N+\tfrac12 N^{1/4}+O(N^{23/160}).
\]
It satisfies $\E R_A(d)\le1$ for every positive difference $d$, where
$R_A(d)=|\{a\in A:a+d\in A\}|$. Put
$H_N=\lfloor N^{3/400}/2\rfloor$.
For every set in its support, every $1\le h,j\le H_N$, and every
$x,y,z\in A$, the equality $hx+jy=(h+j)z$ implies $x=y=z$.
More generally, for $2\le m\le 2H_N$ and $x_1,\ldots,x_m,z\in A$,
even with repeated summands, $x_1+\cdots+x_m=mz$ implies that
every $x_i$ equals $z$.
\end{theorem}

\begin{proof}
Let $b=\lfloor N^{1/4}\rfloor-1$ and $X=N/b$.
The short-interval theorem of Baker, Harman and Pintz \cite[Theorem 1]{difference-moments:bhp}
gives a prime $p\in[X-X^{21/40},X]$ for large $N$.
Since $N\ge(b+1)^4$, we have $X-b^3\ge4b^2$, while
$X^{21/40}=o(b^2)$. Thus $p\ge b^3$.
With $M=bp$ and $K=\lfloor\sqrt{M-b}+b/2\rfloor$ we have
$0\le N-M\le bX^{21/40}=O(N^{103/160})$. The square-root difference
is $O(N^{23/160})$, giving the asserted size. Also
$p\sim N^{3/4}$ and $K=O(p^{2/3})$.

First construct $K$ distinct column residues in $\Z/p\Z$.
Write $H=\lfloor p^{1/100}\rfloor$, $B=\lfloor p^{1/12}\rfloor$,
and $D=\lfloor B/(4H)\rfloor$. One layer of constant squared Euclidean
norm among $\{0,\ldots,D-1\}^{12}$ contains at least
\[
 \frac{D^{12}}{12(D-1)^2+1}\gg p^{11/15}
\]
vectors. For large $p$ this exceeds $K$, and $H\ge H_N$.
Encode a vector $w$ as $f(w)=\sum_{i=0}^{11}w_iB^i$.
If $1\le h,j\le H$, every digit in each of
$hf(w)+jf(w')$ and $(h+j)f(w'')$ is at most
$2H(D-1)<B$. The two encoded integers lie in $[0,B^{12})\subseteq[0,p)$.
Equality modulo $p$ therefore gives the vector equality
$hw+jw'=(h+j)w''$. A strict convex combination of two distinct vectors
of the same norm has smaller norm. Hence $w=w'=w''$.
The same digit argument applies to the sum of any $m\le2H$ encoded
vectors and $m$ copies of one encoded vector. Equality of their
averages on a common sphere forces all the summands to coincide.
Take any $K$ encoded vectors of the layer as the column set $C$.

Use $b$ rows of $p$ columns, with cell $(i,t)$ denoting the integer
$1+ip+t$ for $0\le i<b$ and $0\le t<p$. Assign the balanced row
sizes $S_i\in\{\lfloor K/b\rfloor,\lceil K/b\rceil\}$ in uniformly
random order. Independently choose a uniform affine permutation
$t\mapsto\alpha t+\beta$ of $\Z/p\Z$ with $\alpha\ne0$, apply it to $C$,
and randomly order its $K$ columns. Allocate the first $S_0$ columns to
row zero, the next $S_1$ to row one, and so on. The affine permutation
preserves $hx+jy=(h+j)z$ modulo $p$, and the cell indexing adds the same
constant to every residue. Since each chosen column is used once, an
integer solution in $A$ projects to three identical columns and hence to
one point of $A$. The same projection preserves the $m$-summand
averaging equation.

Any two distinct labelled columns are sent by the affine permutation
to a uniform ordered pair of distinct residues. With $t=K/b$ and
$V=(t-\lfloor t\rfloor)(1-t+\lfloor t\rfloor)$, the probability that
two specified cells in one row are both chosen is
\[
 u=\frac{t^2-t+V}{p(p-1)}.
\]
In two different rows, the probability is zero for the same column,
and for two different columns it equals
\[
 w=\frac{t^2-V/(b-1)}{p(p-1)}.
\]
Indeed the conditional numerators are $S_i(S_i-1)$ and $S_iS_j$,
respectively, and the fixed sum of the exchangeable row sizes yields
$\operatorname{Cov}(S_i,S_j)=-V/(b-1)$ for $i\ne j$.
For $1\le d<p$ it follows that
\[
 \E R_A(d)= b(p-d)u+(b-1)d w .
\]
This expression interpolates between $bp u$ and $(M-p)w$.
For $p\le d<M$ the expectation vanishes if $p\mid d$ and otherwise
equals $(M-d)w\le(M-p)w$. For $d\ge M$ it vanishes.

To bound the first endpoint, $V\le1/4$ and
$(K-b/2)^2\le M-b$ give
\[
 bp u=\frac{(K-b/2)^2/b+b(V-1/4)}{p-1}\le1.
\]
For the second endpoint, $p\ge b^3$ implies
$b/(2\sqrt M)\le1/(2b)$, so
\[
 (M-p)w
 \le\frac p{p-1}\left(1-\frac1b\right)\frac{K^2}{M}
 \le\frac p{p-1}\left(1-\frac{3}{4b^2}-\frac1{4b^3}\right)
 \le1 .
\]
The last inequality uses $1/p\le 1/b^3\le3/(4b^2)$ for $b\ge2$.
\end{proof}

\subsection*{The collision statistic omitted by the relaxation}
Define $C(A)=\sum_{d=1}^{N-1}\binom{R_A(d)}2$. Its value is zero
precisely for Sidon sets.
For the law in the proof of Theorem~\ref{difference-moments:th:main},
\begin{equation}\label{difference-moments:eq:collisions}
                    \E C(A)=(1/6+o(1))N .
\end{equation}
Indeed, uniformly for each fixed number $j\le4$ of prescribed distinct
sites in $[1,M]$, their joint inclusion probability is
$(K/M)^j(1+O(1/b))$. Conditional on the row counts it is a product
of ratios of falling factorials $(S_i)_{j_i}/(L)_{j_i}$,
where $S_i=t+O(1)$ and $t\asymp b$. The number of unordered pairs
of distinct edges of equal positive length in $[1,M]$ is
$\sum_{d=1}^{M-1}\binom{M-d}{2}=\binom M3$. The $O(M^2)$ pairs that
share a vertex use three sites. Their contribution is
$O(M^2(K/M)^3)=O(\sqrt M)$. Each remaining pair uses four sites, and
$\binom M3(K/M)^4\sim M/6$.

The block law thus supplies a feasible point for the averaged
inequalities while producing many repeated differences in expectation.
The exact extremal question would require showing $C(A)>0$ for
\emph{every} $A$ above the conjectured upper threshold. Equation
\eqref{difference-moments:eq:collisions} establishes this only on average for the stated
law. The construction gives no lower bound on $h(N)$.

\subsection{How far out are the first missing differences?}

The classical short-difference argument uses the overlap of two interval
indicators, whose value at displacement $d$ is $(T-d)_+$.
O'Bryant's exact identity, restated by Carter, Hunter and O'Bryant in
\href{https://arxiv.org/pdf/2310.20032}{Theorem 1.1 of
\emph{On the Diameter of Finite Sidon Sets}}, explicitly subtracts
$\sum_{1\le d<T,\ d\notin A-A}(T-d)$, with a factor of two in the
second-moment bound, as well as a separate variance term. Here we retain
the missing differences after splitting into residue classes. A tent in
place of an interval indicator gives a quadratic loss at small
displacements.

\begin{theorem}\label{difference-moments:thm:moment-holes}
For every integer Sidon set $A\subseteq[1,N]$ of size $k\ge2$ and
every positive integer $q$, let $h_1<h_2<\cdots$ list the positive
integers $h$ for which $qh\notin A-A$. Set $m=\lfloor k/2\rfloor$.
Then
\[
 k-\sqrt N\ \le\ \frac q{\sqrt N}
 +\frac4{3^{3/4}}
 \left(\frac{q^3}N\sum_{i=1}^m h_i^2\right)^{1/4}.
\]
In particular, for fixed $q$ and $0<\delta\le1/4$, if
$h_m\le N^{3/4-\delta}$ then
$k-\sqrt N=O_q(N^{1/4-\delta/2})$. For $h_m=O(\sqrt N)$ the
upper error is $O_q(N^{1/8})$, with the constant also depending
on the implied bound on $h_m/\sqrt N$.
\end{theorem}

\begin{theorem}\label{difference-moments:thm:missing-differences}
Let $A\subseteq[1,N]$ be an integer Sidon set of size $k\ge1$.
For integers $q\ge1$, $H\ge1$, put
\[
 \mathcal M=\{1\le h\le H:qh\notin A-A\},\qquad
 M=|\mathcal M|,\qquad D=(k/2-M)_+ .
\]
If $C>0$, $H\le Ck$ and $N\ge(4q)^4$, then with
$B_{q,C}=2q+2+16C^3$ one has
\begin{equation}\label{difference-moments:eq:missing-eighth}
 k-\sqrt N\le B_{q,C}\max\{N^{1/8},\sqrt D\}.
\end{equation}
In particular, $M\ge k/2$ gives an $O_{q,C}(N^{1/8})$ upper error.
Conversely, if $u=k-\sqrt N>B_{q,C}N^{1/8}$, then
\[
 M\le k/2-(u/B_{q,C})^2.
\]
This holds simultaneously for each choice of $q,H,C$ meeting the stated
hypotheses and its corresponding threshold on $u$.
\end{theorem}

\begin{proof}
Set $n=\lceil N/q\rceil$. In each residue class $r$ modulo $q$ take
the quotient coordinates of the points of $A$ in that class and call
the resulting set $A_r$. It lies in an interval of at most $n$ sites.
Let $k_r=|A_r|$ and $V_q=\sum_r(k_r-k/q)^2$.
For every $h>0$, $\sum_r R_{A_r}(h)=R_A(qh)\le1$.

For any integer $T\ge1$, define $f(j)=(1-|j|/T)_+$ on $\Z$.
It has sum $T$, squared norm $J=(2T^2+1)/(3T)\le T$, and
$\sum_j(f(j+1)-f(j))^2=2/T$. Its autocorrelation
$L(h)=\sum_j f(j)f(j+h)$ is nonnegative, has sum $T^2$, and obeys
\[
 0\le J-L(h)=\tfrac12\sum_j(f(j+h)-f(j))^2\le h^2/T .
\]
The last bound follows by writing the shift difference as $h$ first
differences and applying the triangle inequality in $\ell^2$.
Each convolution $1_{A_r}*f$ has sum $k_rT$ and support in at most
$n+2T-2$ consecutive sites. Consequently
\begin{align*}
 \frac{T^2\sum_r k_r^2}{n+2T-2}
 &\le \sum_r\|1_{A_r}*f\|_2^2
  =kJ+2\sum_{h>0}R_A(qh)L(h) \\
 &\le T^2+(k-1-2M)J+\frac{2}{T}\sum_{h\in\mathcal M}h^2 .
\end{align*}
Since $q\sum_r k_r^2=k^2+qV_q$ and $q(n+2T-2)\le N+2qT$,
this proves the finite inequality
\begin{equation}\label{difference-moments:eq:missing-finite}
 k^2+qV_q\le (N+2qT)
 \left(1+\frac{2D}{T}+\frac{2}{T^3}\sum_{h\in\mathcal M}h^2\right)
\end{equation}
for all positive $N,q,H,T$ under the Sidon hypothesis.

The distinct positive differences give $\binom k2\le N-1$ and hence
$k\le2\sqrt N$. Set $W=\max\{N^{1/8},\sqrt D\}$ and
$T=\lceil\sqrt N W\rceil$. Then $W\le N^{1/4}$ and
$2qT\le4qN^{3/4}\le N$. Also
$\sum_{h\in\mathcal M}h^2\le H^3\le 8C^3N^{3/2}$.
Using $D\le W^2$ and $W^4\ge\sqrt N$, we obtain from
\eqref{difference-moments:eq:missing-finite}
\[
 k^2\le N+4q\sqrt N W+4\sqrt N W+32C^3N/W^3
 \le N+2B_{q,C}\sqrt N W .
\]
For $k\ge\sqrt N$, division by $k+\sqrt N\ge2\sqrt N$ proves
\eqref{difference-moments:eq:missing-eighth}. For smaller $k$ it holds immediately.
The inverse assertion follows because $u>B_{q,C}N^{1/8}$ forces
$\sqrt D\ge u/B_{q,C}>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{difference-moments:thm:moment-holes}]
The counting argument for \eqref{difference-moments:eq:missing-finite} works with
any finite subset $E$ of the omitted positive indices $h$.
Writing $S_E=\sum_{h\in E}h^2$ and $\Delta=(k-1-2|E|)_+$, it gives
\[
 k^2+qV_q\le (N+2qT)(1+\Delta/T+2S_E/T^3).
\]
Apply the arithmetic--geometric mean inequality to
$1+2qT/N$ and $1+\Delta/T+2S_E/T^3$. For every integer $T\ge1$ this
yields
\begin{equation}\label{difference-moments:eq:hole-amgm}
 \sqrt{k^2+qV_q}-\sqrt N
 \le \frac{qT}{\sqrt N}
       +\frac{\sqrt N\,\Delta}{2T}
       +\frac{\sqrt N\,S_E}{T^3}.
\end{equation}
Take $E=\{h_1,\ldots,h_m\}$, so that $\Delta=0$ and $S_E>0$.
The first and last terms on the right have their continuous minimum at
$T_*=(3NS_E/q)^{1/4}$. Replacing $T_*$ by $\lceil T_*\rceil$ adds at
most $q/\sqrt N$. This proves the result, including with
$\sqrt{k^2+qV_q}$ on the left in place of $k$.
Finally $m\le\sqrt N$ by the elementary bound $k\le2\sqrt N$,
so $S_E\le\sqrt N\,h_m^2$.
\end{proof}

\begin{corollary}\label{difference-moments:cor:inverse-holes}
Put $u=k-\sqrt N$. If $u\ge8q/\sqrt N$, then every integer
$1\le H\le N^{1/4}u^2/(16q^{3/2})$ satisfies
\[
 \#\{1\le h\le H:qh\notin A-A\}
 \le \frac{k-1}{2}-\frac{3u^2}{32q}.
\]
\end{corollary}

\begin{proof}
Choose at most $m=\lfloor k/2\rfloor$ of the missing indices in
$[1,H]$, taking as many as possible, and denote them by $E$. Then
$S_E\le\sqrt N H^2$. In \eqref{difference-moments:eq:hole-amgm} take
$T=\lceil\sqrt N u/(4q)\rceil$. The first term is at most $3u/8$,
the third at most $64q^3 S_E/(Nu^3)\le u/4$, and the middle term
at most $2q\Delta/u$. Thus $\Delta\ge3u^2/(16q)>0$.
This forces $|E|<m$, hence $E$ contains every missing index up to
$H$. Substitution of $\Delta=k-1-2|E|$ yields the bound.
\end{proof}

For instance, take $q=2$ and $H=\lceil k/2\rceil$. If every two
distinct elements of $A$ of the same parity differ by more than $2H$,
then $M=H$. The eighth-root bound holds here without any restriction
on the lengths of the odd differences. More generally,
\eqref{difference-moments:eq:missing-eighth} allows the omitted multiples to occur at
nonconsecutive positions anywhere within the prescribed range.

\begin{corollary}\label{difference-moments:cor:missing-surplus}
Under the hypotheses of Theorem~\ref{difference-moments:thm:missing-differences}, if
$M\ge k/2+(6q+48C^3)N^{1/4}$, then $k\le\sqrt N$.
\end{corollary}

\begin{proof}
Put $S=M-k/2\ge0$ and $T=\lceil N^{5/8}\rceil$. In the proof above,
keep the negative term $-(2S+1)J$ before taking the positive part.
Since $J\ge2T/3$ and $N+2qT\le2N$, this gives
\[
 k^2\le N+4qN^{5/8}-\tfrac23 S N^{3/8}
       +32C^3N^{5/8}.
\]
At the stated surplus this is at most $N$.
\end{proof}

The hypothesis can be tested on a full Singer difference set. Let
$v=s^2+s+1$ for a prime power $s$, set $N=v$, $k=s+1$, and take
the integer representatives of a uniformly translated perfect
difference set in $\Z/v\Z$. For $1\le d<v$, the unique directed
modular pair of displacement $d$ crosses the cut for exactly $d$ of
the $v$ translates. These are precisely the translates missing the
positive integer difference $d$. Thus for $qH<v$,
\[
 \E M=\frac{qH(H+1)}{2v}.
\]
For fixed $q,C$ and $H\le Ck$ there is a translate with only
$O_{q,C}(1)$ missing differences in this range.
More generally, for fixed $q$ and $0<c<1$, take
$H=\lfloor c v^{3/4}/\sqrt q\rfloor$. The mean is
$(c^2/2+o(1))\sqrt v<\lfloor k/2\rfloor$ for large $v$, so some
translate has $h_{\lfloor k/2\rfloor}>H$. For $H=v^{3/4-\delta}$
(rounded down), any fixed $\delta>0$ with $H\ge1$ gives
$\mathbb P(M\ge\lfloor k/2\rfloor)=O_q(v^{-2\delta})$ by Markov's
inequality. The location hypothesis of Theorem~\ref{difference-moments:thm:moment-holes}
therefore fails on most such cuts even though their size is exactly
$s+1$.

\subsection*{Three-term sums determine the affine coordinate}

Let $A\subseteq[0,N-1]$ be an integer Sidon set of size $k$, and let
$D=A-A$. Each nonzero $d\in D$ has unique endpoints $a_d,b_d\in A$
with $a_d-b_d=d$. For a map $\phi:A\to G$ into an abelian group set
$F(d)=\phi(a_d)-\phi(b_d)$ and $F(0)=0$. For an integer $L\ge1$ write
\begin{align*}
 B_L(\phi)&=\#\{(d,e):d,e,d+e\in D\cap[-L,L],\
                            F(d)+F(e)\ne F(d+e)\},\\
 r(\phi)&=\min_{b,g\in G}\#\{a\in A:\phi(a)\ne b+ag\}.
\end{align*}
Pairs in $B_L$ are ordered. For $f=d+e$ each failed test corresponds to
the ordered integer equality
\[
 a_d+a_e+b_f=b_d+b_e+a_f
\]
whose two image sums differ. A failed test uses only nonzero
$d,e,f$, since $F$ is odd. Conversely, any ordered equality of two
three-term sums broken by $\phi$ determines the three differences by
pairing the coordinates in these positions. All are nonzero: cancellation
of a common summand would leave two equal unordered pairs by the Sidon
property. Thus $B_{N-1}$ counts the broken ordered equalities exactly.
Order two imposes no restrictions on $\phi$ here. For an order-two
extension theorem on sparse random subsets of cyclic groups, see
Conlon and Gowers \cite{difference-moments:cg-hom}.

\begin{theorem}\label{difference-moments:thm:ternary-rigidity}
Suppose $k/\sqrt N\to1$. Set $\lambda=1/4096$ and
$\Delta=N^{3/4}+(N-k^2)_+$. There are absolute constants $c,C>0$ such
that for all sufficiently large $N$, all integers
$C\Delta\le L\le\lambda N$, and every $\phi:A\to G$,
\begin{equation}\label{difference-moments:eq:ternary-rigidity}
 cLm\min\{r(\phi),m\}\ \le\ B_L(\phi)\ \le\ CLm\,r(\phi),
 \qquad m=L/\sqrt N.
\end{equation}
In particular the number of all broken ordered three-term equalities
is comparable to $k^3r(\phi)$ with absolute constants. If $\phi$
preserves every three-term equality tested up to $L$, then $\phi$ is
the restriction of an affine map on $\Z$.
\end{theorem}

\begin{proof}
\emph{Local counts.}
For $T=\lceil N^{3/4}\rceil$ and $n=N+T-1$ let $X_j$ count the
intervals $[a,a+T-1]$, $a\in A$, containing $j$.
Over $0\le j<n$ their mean is $\mu=kT/n$ and
\[
 \sum_j(X_j-\mu)^2
 \le T(k-1)+T^2(1-k^2/n)\ll T^2\Delta/N .
\]
This follows by summing the intersection lengths of the intervals of
each positive lag, using that a given lag occurs at most once.
For an interval $I=[u,u+s-1]\subseteq[0,N-1]$ with $s\ge T$, sum $X_j$
over $[u+T-1,u+s-1]$ for a lower bound on $T|A\cap I|$, and over
$[u,u+s+T-2]$ for an upper bound. Cauchy--Schwarz gives
\[
 \frac{k(s-T+1)}n-O\!\left(\sqrt{s\Delta/N}\right)
 \le |A\cap I| \le
 \frac{k(s+T-1)}n+O\!\left(\sqrt{(s+T)\Delta/N}\right).
\]
Hence $|A\cap I|\asymp s/\sqrt N$ for $s\ge C_1\Delta$, with an
absolute $C_1$. For $s$ a fixed positive fraction of $N$ the count is
$(s/N+o(1))k$, uniformly in the starting point.

Apply the same variance identity with $T'=2L$. A missing positive
lag $h\le L$ subtracts $2(T'-h)\ge 2L$ from the upper bound on the
variance. Using nonnegativity of the variance and symmetry of $D$,
\[
 M:=|[-L,L]\setminus D|
 \le 2k+4L\frac{(N-k^2)_++2L}{N}\le L/100.
\]
The last inequality already holds for $512k\le L\le\lambda N$
for sufficiently large $N$, since $(N-k^2)_+=o(N)$.

\emph{Repair of short differences.}
Write $B=B_L(\phi)$, $J=[-\lfloor L/4\rfloor,\lfloor L/4\rfloor]$
and $R=\lfloor L/16\rfloor$. For $|t|\le R$ let
$S_t=\{x\in J:x,x+t\in D\}$. At most $2M$ points of $J$ are missing.
On $S_t$ color $x$ by $F(x+t)-F(x)$. Among ordered pairs
$(x,y)\in S_t^2$ with $y-x\in D$, at most $2B$ have different
colors: one of $(x,y-x),(x+t,y-x)$ must be a failed test, and
each of these two maps is injective for fixed $t$.
Each pair of differently colored points has at least
$|S_t|-2M\gg L$ common neighbors $w$ with $w-x,w-y\in D$.
One of the two edges to $w$ also has different colors. Counting the
triples $(x,y,w)$ using this edge gives $O(LB)$, hence there are
$O(B)$ differently colored ordered pairs in all of $S_t^2$.
If the color class sizes are $n_i$ and their sum is $s_t$, then
$s_t^2-\sum_i n_i^2\ge s_t(s_t-\max_i n_i)$. Some value $g_t$
therefore occurs at all but $O(B/L)$ bases in $S_t$.

First suppose $B\le\zeta L^2$ for a sufficiently small absolute
$\zeta>0$. Given $|s|,|t|,|s+t|\le R$, choose $x,x+s\in J$ with
$x,x+s,x+s+t\in D$ at which the increments for $s,t,s+t$ all take
their respective modal values. The interval overlap has size at least
$|J|-R$ and the three domain and three color conditions cost at most
$3M+O(B/L)$ choices. Telescoping gives $g_{s+t}=g_s+g_t$.
In particular $g_t=tg_1$ on $[-R,R]$. Each $d\in D\cap[-R,R]$
with $F(d)\ne dg_1$ now yields $\gg L$ failed tests $(x,d)$ because
the modal increment occurs at $\gg L$ bases. Thus only $O(B/L)$
short signed differences have this property.

\emph{Recovery on $A$.}
Color $a\in A$ by $\phi(a)-ag_1$. Every pair with different colors
at distance at most $R$ has one of the exceptional differences. By
Sidon uniqueness there are $O(B/L)$ such ordered pairs. Partition
$[0,N-1]$ into $\lceil128N/L\rceil$ consecutive intervals with lengths
differing by at most one. Each length is between $L/256$ and $L/100$
for large $N$, and each interval contains $\asymp m$ points if the
constant in $L\ge C\Delta$ was chosen large enough. Two neighbors
together have diameter less than $R$.

If any block has no strict majority color, it has $\gg m^2$ differently
colored pairs. If strict majorities differ in two neighboring blocks,
their cross pairs give the same bound. Otherwise all blocks share
one majority color $b$. Every point of another color sees $\gg m$
points of color $b$ in its own block, and there are at least
$r(\phi)$ such exceptions. These alternatives prove the lower bound
in \eqref{difference-moments:eq:ternary-rigidity}. In the case $B>\zeta L^2$ the same
bound follows directly from $Lm^2=L^3/N\le L^2$.

For the upper bound choose an affine map attaining $r(\phi)$. A changed
point is incident with $O(m)$ signed differences of length at most $L$
by the interval count, enlarging a boundary interval if necessary.
A failed test contains one of these differences among $d,e,d+e$,
and each occurs in $O(L)$ tests. This proves the upper bound.
At $L=\lfloor\lambda N\rfloor$ one has $m\asymp k$ and
$B_{N-1}\ge B_L\gg k^3r(\phi)$. Conversely a changed point in one
of the six positions leaves $k^2$ choices for the other terms on the
same side. The other side of that equality has at most $2k$ ordered
representations by fixing its first term and using the Sidon property.
Hence $B_{N-1}\le12 k^3 r(\phi)$.
\end{proof}

\begin{proposition}\label{difference-moments:prop:ternary-gap}
Keep $k/\sqrt N\to1$, and let $512k\le L\le\lambda N$. For
$g\in G$ write $Q_L(g)=\#\{d\in D\cap[-L,L]: F(d)\ne dg\}$.
Then, with absolute constants,
\[
                 B_L(\phi)\asymp L\min_{g\in G} Q_L(g).
\]
Consequently $\phi$ passes all the tests up to $L$ precisely when it
has one common slope $g$ and a possibly different intercept on each
run of consecutive marks separated by gaps of at most $L$.

Let $G_A$ be the largest gap between successive marks (excluding both
end margins). Let $L_3(A)$ be the least positive integer range whose
tests force every map into every abelian target to be affine on $A$.
Then for all sufficiently large members,
\[
 G_A\le L_3(A)\le\max\{G_A,512k\}.
\]
In particular $L_3(A)=G_A$ whenever $G_A\ge512k$.
\end{proposition}

\begin{proof}
For each $g$ a broken test contains at least one exceptional difference,
which occurs in $O(L)$ tests. For the reverse estimate we may suppose
$B=B_L(\phi)\le\zeta L^2$, since $Q_L(g)\le2L$ always. The repair
argument above used only $M\le L/100$. With $g=g_1$ it gives $O(B/L)$
exceptions in $[-R,R]$. Extend this estimate from $[-s,s]$ to
$[-s',s']$ for $R\le s<L$ and $s'=\min(L,\lfloor3s/2\rfloor)$.
For each $|d|\le s'$ there are at least $s/2$ choices of $x$ with
$|x|,|d-x|\le s$. Remove at most $2M$ choices with a missing lag
and twice the previous number of exceptions. At least $L/250$
remain for large $L$ and sufficiently small $\zeta$, since
$R/2\ge L/33$. If $d\in D$ and $F(d)\ne dg$, every one of these
choices yields a failed test $(x,d-x)$. Distinct $d$ yield disjoint
tests, so this step gives at most $250 B/L$ exceptions. A fixed number
of steps covers $[-L,L]$, choosing $\zeta$ small enough for both the
initial bound and the value $250$. This proves the estimate.

At zero failures, every pair at distance at most $L$ has the same
increment as the common slope; the intercept is constant on each
connected component of this graph. Conversely every such assignment
has $F(d)=dg$ for all tested differences. If $L<G_A$, assigning the
two integer values $0$ and $1$ on opposite sides of a largest gap
passes all the tests and fails to be affine, as $k\ge3$. Finally
$G_A=o(N)$ by the fixed-fraction interval count. Taking
$L=\max\{G_A,512k\}$ in the first assertion connects all marks.
\end{proof}

For a cyclic perfect difference set of size $k$ and period
$v=k^2-k+1$, unwrap at a gap other than one of maximum length $G_*$
(or at a different gap in case of a tie), keeping a maximum gap in
the interior. If $G_*\ge512k$ then $L_3=G_*$ for this placement.
Moving the cut to that maximum gap gives $k$ marks on $v-G_*+1$
sites, with excess
\[
 \frac{k+G_*-2}{k+\sqrt{v-G_*+1}} .
\]
Thus in the range $G_*/k\to\infty$, the largest possible excess from
placing all marks in one interval has order $L_3/k$. An upper bound
on this testing radius of $O_\varepsilon(k^{1+\varepsilon})$ for every
$\varepsilon>0$ would rule out a polynomial excess by this construction.

For Ruzsa's standard representatives, the exact pairs $(p,L_3)$
are $(11,32)$, $(13,41)$, $(31,83)$, $(61,312)$ and $(97,516)$ in
the five examples tested, taking the least positive primitive root
in each prime field. A largest gap gives the lower bound.
For the upper bound start with increments $F(\pm1)=\pm g$ and
adjoin a realized lag $u+v$ whenever both summands are known and the
three lags are in range. This certifies the slope on every consecutive
gap. For $p=11,13$, direct enumeration of ordered three-term sums gives
respectively $2376$ and $5094$ nontrivial equalities. Their
multiplicities agree with those from signed differences for every
pair of unordered triples (\texttt{check\_ternary.py}).

The saturation at $m$ in the lower bound occurs in actual integer
Sidon sets. In the range of the theorem take
$\phi(a)=\mathbf{1}_{\{a\ge N/2\}}\in\Z$. The two halves contain
$(1/2+o(1))k$ points each. An integer affine function of nonzero slope
agrees on at most two points, so $r(\phi)=(1/2+o(1))k$. A short
difference with $F(d)\ne0$ must cross the midpoint, and its two
endpoints lie in intervals of length $L$ with $O(m)$ marks each.
Only $O(m^2)$ differences qualify, giving $B_L(\phi)=O(Lm^2)$
even when $L=o(N)$.

\begin{corollary}\label{difference-moments:cor:ternary-models}
If $\phi$ injects $A$ into a Sidon set in a finite abelian group $G$,
then it breaks at least
\[
 c'k^3\big(k-\sqrt{\exp(G)}-1\big)_+
\]
ordered three-term equalities, for an absolute $c'>0$.
If a map between two integer Sidon sets in $[0,N-1]$ is a bijection
and breaks $o(k^4)$ such equalities, then it agrees with $a\mapsto
\pm a+b$ on $k-o(k)$ points. Both assertions assume $k/\sqrt N\to1$.
\end{corollary}

\begin{proof}
The points of agreement with $b+ag$ lie in the coset of a cyclic
subgroup of order $s\le\exp(G)$. Their distinct images give at most
$\sqrt{s}+1$ points, by counting ordered nonzero differences there.
Apply Theorem~\ref{difference-moments:thm:ternary-rigidity}. In the integer case
$r(\phi)=o(k)$, and the surviving points span $(1-o(1))N$ by the
fixed-fraction interval count. Injectivity rules out slope zero, and
the image diameter bounds the absolute integer slope by one.
\end{proof}

In particular the integer-to-model map to a Sidon parabola in
$(\mathbb F_p)^2$ for odd prime $p$ breaks $\gg k^4$ equalities
whenever $k\sim p$. There are at most $2k^4$ equalities in total, by
the representation bound in the proof. Thus a positive fraction is
lost even if the placement in the integer interval is chosen freely.

\subsection*{The size of an ambient finite model}

\begin{theorem}\label{difference-moments:thm:ternary-scale}
Let $D_0$ be a Sidon set of size $d\ge2$ in a finite abelian group of order
$v$, with $t=v-1-d(d-1)$ missing nonzero differences. Write
$P=\sqrt{d-1+t}$ and $\mu=Nd/v$. If an injection
$\phi:A\to D_0$ agrees with an affine map at $k-r$ points, then
\begin{equation}\label{difference-moments:eq:ternary-scale}
 k-r\le \mu+P+\sqrt{2P(N-1)d/v}.
\end{equation}
This estimate requires only $A\subseteq[0,N-1]$. The maximum modulus of
the nonprincipal Fourier coefficients of $1_{D_0}$ can replace $P$.

Now suppose $A$ is Sidon, $k\sim\sqrt N$, $d\sim\sqrt v$, and an
injection of $k-o(k)$ marks of $A$ into $D_0$ breaks $o(k^4)$ ordered
three-term equalities on its domain. If $d+t=o(N)$, then $v\sim N$,
the ambient group is cyclic, and the slope of the recovered affine
map generates it. These conclusions apply if $v=O(N)$, or if
$t=O(d)$ and $v=o(N^2)$.

For perfect $D_0$ and fixed $0<\delta<1$, throughout
\[
                   (1+\delta)N\le v\le(1-\delta)N^2
\]
every injection from $k-o(k)$ marks of $A$ into $D_0$ breaks
$\gg_\delta k^4$ ordered three-term equalities on its domain.
The leading constant one at the quadratic endpoint is sharp.
\end{theorem}

\begin{proof}
Each nonprincipal unnormalized Fourier coefficient
of $1_{D_0}$ has modulus at most $P$: its squared modulus is
$d-1$ minus the sum of that character over the missing differences.
Let $g$ be the slope, $s$ its order, $j=v/s$, and $b$ the intercept.
On $\Z/s\Z$ set $w(u)=1_{D_0}(b+ug)$. Its zero Fourier coefficient
is $d/j+O(P)$ with error at most $P$ and every other coefficient is
at most $P$ in modulus. Indeed, extend each character of
$\langle g\rangle$ to the full finite abelian group and project onto
the coset by averaging over the $j$ characters trivial on the subgroup.
In the average for a nontrivial subgroup character all extensions are
nonprincipal. For the trivial one exactly one term has modulus $d$
and contributes $d/j$.

The agreeing images are distinct and lie on an arc of length
$H=\min(N,s)$ in these coordinates. For any integer $m\ge1$ put
$u=H+m-1$. If $u\ge s$, the full coset gives the upper
bound $d/j+P\le ud/v+P\sqrt{u/m}$. Otherwise take intervals $U,V$
of lengths $u,m$ in $\Z/s\Z$ so that the normalized convolution
$f=1_U*1_V/m$ equals one on the specified $H$-arc. Its mean is $u/s$,
and nonnegativity makes it an upper bound for the arc indicator.
Every Fourier coefficient of $w-d/v$, including the zero coefficient,
has modulus at most $P$. Fourier inversion, Cauchy--Schwarz and
Parseval yield
\[
 \sum_x w(x)f(x)\le\frac{ud}{v}
     + \frac{P}{sm}\sum_{\xi}|\widehat{1_U}(\xi)\widehat{1_V}(\xi)|
 \le \frac{ud}{v}+P\sqrt{u/m}.
\]
This gives
\[
 k-r\le (N+m-1)d/v+P\sqrt{1+(N-1)/m}.
\]
For $N\ge2$ choose
$m=\lceil\sqrt{P(N-1)v/(2d)}\rceil$ and use
$\sqrt{1+x}\le1+x/2$. This proves \eqref{difference-moments:eq:ternary-scale}, including
slopes of nontrivial index. The case $N=1$ follows by taking $m=1$.

On $k-o(k)$ marks, Theorem~\ref{difference-moments:thm:ternary-rigidity} recovers affine
agreement at $k-o(k)$ points. Injectivity gives
$d\ge k-o(k)$, hence $\liminf\sqrt{v/N}\ge1$ and $\mu=O(k)$.
As $P=o(k)$, \eqref{difference-moments:eq:ternary-scale} gives
$\limsup\sqrt{v/N}\le1$. The agreeing images
are Sidon in one coset, so $s-1\ge(1-o(1))k^2=(1-o(1))v$.
The integer index $v/s$ must eventually equal one.
If $v=O(N)$ then $t=o(v)$ since $d\sim\sqrt v$. If $t=O(d)$ and
$v=o(N^2)$ then $d+t=O(\sqrt v)=o(N)$ as required.

For the last assertion $v=d^2-d+1$, and $P=\sqrt{d-1}$.
After dividing \eqref{difference-moments:eq:ternary-scale} by $\sqrt N$, the mixed term
is $O(v^{-1/8})$, uniformly in $N$. The other terms are asymptotic to
$\sqrt{N/v}$ and $(v/N^2)^{1/4}$. For $v\le N^{3/2}$ the second is
$o(1)$ and the first is at most $(1+\delta)^{-1/2}$. For $v>N^{3/2}$
the first is $o(1)$ and the second is at most $(1-\delta)^{1/4}$.
Thus every affine map disagrees with $\gg_\delta k$ labels on the
domain of the injection. Theorem~\ref{difference-moments:thm:ternary-rigidity} gives the
claimed number of broken equalities.
\end{proof}

The quadratic threshold is attained with no broken equation. Take a
prime power $q$, put $N=q^2+q+1$, and put $v=q^4+q^2+1$. In the
Singer construction over $\mathbb F_{q^2}$ the ambient group is
$\mathbb F_{q^6}^{*}/\mathbb F_{q^2}^{*}$ of order $v$.
Its trace-zero projective points form a perfect difference set.
The natural map from $\mathbb F_{q^3}^{*}/\mathbb F_q^{*}$ embeds
a cyclic subgroup of order $N$, since the two subfields intersect in
$\mathbb F_q$. For $z\in\mathbb F_{q^3}$,
\[
 \operatorname{Tr}_{q^6/q^2}(z)=z+z^{q^2}+z^{q^4}
     =z+z^{q^2}+z^q=\operatorname{Tr}_{q^3/q}(z).
\]
The subgroup slice is exactly the small Singer difference set. Choose
its ordinary integer representatives $A$ in $[0,N-1]$ in the
exponent coordinate of the small group. They give $q+1\sim\sqrt N$
marks with an injective affine map to the large perfect set.
Here $v/N^2\to1$ and the slope has order $N$. This example locates
the limit of the ambient-size obstruction.

\subsection*{A sixth-root error at the critical window length}

\begin{theorem}\label{difference-moments:thm:critical-window}
Let $D_0$ be a set of $d$ points in a finite abelian group of order $v$,
and suppose $|\widehat{1_{D_0}}(\chi)|\le P$ at every nonprincipal
character. On an arbitrary progression $b+ng$, $0\le n<N$, let $K$
be the number of distinct points of $D_0$ encountered. With
$\mu=Nd/v$, one has, for an absolute constant $C$,
\[
                         K\le P+C\big(\mu+P^{1/3}\mu^{2/3}\big).
\]
For the Singer, Bose--Chowla and Ruzsa Sidon constructions with field
parameter $q$ (prime in the Ruzsa case), their periods are respectively
$v=q^2+q+1,\ q^2-1,\ q(q-1)$. Uniformly for all such progressions,
\[
 K\le \sqrt q+O(q^{1/6})\qquad (N=q).
\]
More generally $K\le\sqrt N+O_C(q^{1/6})$ for
$|N-q|\le Cq^{2/3}$. There is an absolute $C_0$ such that
$K\le\sqrt N$ for every
\[
                   q+C_0q^{2/3}\le N\le v-C_0q^{3/2}
\]
and all sufficiently large $q$.
\end{theorem}

\begin{proof}
Keep the coset coordinates $w,s$ used in Theorem~\ref{difference-moments:thm:ternary-scale}.
Every Fourier coefficient of $w-d/v$ has modulus at most $P$.
Write $H=\min(N,s)$. Choose an integer $T\ge2H$. When $s\le4T$ the
coset count gives $K\le P+4Td/v$. Otherwise on $\Z/s\Z$ take
$f(x)=(1-|x|/T)_+$ using the centered coordinate and let
\[
 J=\sum_x f(x)^2=\frac{2T^2+1}{3T},\qquad
 W(x)=\frac1J\sum_y f(y)f(y+x).
\]
The Fourier coefficients of $W$ are nonnegative, $W(0)=1$, and
$\sum_x W(x)=T^2/J\le3T/2$. Since
$\sum_y |f(y+1)-f(y)|^2=2/T$, the shift inequality gives
$1-W(x)\le x^2/(TJ)$. Center the $H$-arc at an integer midpoint.
Throughout it $W\ge1-\alpha$ for $\alpha=3H^2/(8T^2)\le3/32$.
Fourier inversion bounds the error on each translate of $W$ by
$P s^{-1}\sum_\xi\widehat W(\xi)=P$. Multiplying the indicator
bound by $w$ and summing therefore gives
\[
 K\le\frac{P+3Td/(2v)}{1-\alpha}
 \le P+O\big(Td/v+P(H/T)^2\big).
\]
This last bound also holds in the short-coset case. Choose
$T=\lceil 2H+(PH^2v/d)^{1/3}\rceil$ when $d>0$, obtaining the
first assertion. The empty set is immediate.

The three constructions all have $d=q+O(1)$ and $P\le\sqrt q$.
For Singer this follows from the perfect difference property. The
Bose--Chowla set has all nonzero differences outside the subgroup
of size $q-1$, each exactly once. Squaring a nonprincipal coefficient
therefore gives either $1$ or $q$ as its squared modulus. For Ruzsa
use coordinates $(j,\gamma^j)$ in $\Z/(q-1)\times\mathbb F_q$, with
$\gamma$ primitive. All differences with both coordinates nonzero
occur once, since for fixed $h\ne0$ the second coordinate is
$\gamma^j(\gamma^h-1)$. The corresponding squared moduli are
$0,1,q$ according to which character coordinates are trivial.
When $q/2\le N\le2q$, the mean $\mu$ is bounded. Thus
$K\le\sqrt q+C_1q^{1/6}$ there. The asserted upper error around $q$
and $K\le\sqrt N$ for $q+C_0q^{2/3}\le N\le2q$ follow by subtracting
square roots.

For $2q\le N\le v/2$ use \eqref{difference-moments:eq:ternary-scale}, whose proof bounds
the count on every progression. After division by $\sqrt N$ its bound
is at most
\[
 (1+O(q^{-1}))\sqrt{N/v}+\sqrt{q/N}+O(q^{-1/4}).
\]
Splitting at $N=q^{3/2}$, one of the first two terms is $o(1)$ and the
other is at most $1/\sqrt2+o(1)$. For $N\ge v/2$ a proper subgroup
meets $D_0$ in at most $d/2+P$ points in any coset, less than $\sqrt N$
for large $q$. A generating step gives the ordinary cyclic interval
coordinates. Write $H'=v-N$, $m=\lceil H'/4\rceil$ and $u=H'-m+1$.
A translate of the convolution of two interval indicators of lengths
$u,m$, divided by $m$, is at most one and supported in the complementary
$H'$-arc. Its mean is $u/v$ and its normalized Fourier $\ell^1$ norm
is at most $\sqrt{u/m}\le2$. The complementary arc therefore has
at least $3H'd/(4v)-2P$ marks. Since
\[
 d-\sqrt N\le O(1)+\frac{H'/\sqrt v}{1+1/\sqrt2},
\]
this removes enough marks for $H'\ge C_0q^{3/2}$, after fixing $C_0$
sufficiently large.
\end{proof}

In the preceding subfield example the critical window itself can hold
all the small marks for a nongenerating step. Write $q=s^2$ for the
large field parameter. The small cyclic set has $s+1$ marks in period
$s^2+s+1$ and all its successive cyclic gaps are distinct. Its
largest gap is at least $s+2$, since $s+1$ distinct lengths at most
$s+1$ would sum to $(s+1)(s+2)/2<s^2+s+1$ for $s\ge2$.
Cutting across that gap places all $s+1=\sqrt q+1$ marks in a
progression of length $q$ inside the large model.

For an injective, approximately three-term preserving map into one of
these models, the number of agreeing points with its closest affine
map is at most $K$. In particular at $N=q$, a dense integer Sidon set
with excess $u=k-\sqrt N$ forces
$\gg k^3(u-C_1N^{1/6})_+$ broken ordered equalities. The Fourier bound
also applies to exact interval cuts without using the three-term theorem.

\begin{proposition}\label{difference-moments:prop:critical-fourier-barrier}
The sixth-root term is sharp using only the mean, nonnegativity and a
cap on the nonprincipal Fourier coefficients. For every sufficiently
large integer $q$, there are weights $w:\Z/(q^2+q+1)\Z\to[0,1]$ with
total mass $q+1$ and $|\widehat w(\xi)|\le\sqrt q$ for $\xi\ne0$,
and a $q$-arc of mass at least $\sqrt q+cq^{1/6}$ for an absolute
$c>0$.
\end{proposition}

\begin{proof}
For $2\le l<v/2$ let $K_l$ be the probability distribution of the
difference of two independent uniform elements of $[0,l-1]$ in
$\Z/v\Z$. Its maximum is $1/l$, its support has length $2l-1$, and
its Fourier coefficient at $\theta=\xi/v$ is
$|\sum_{j=0}^{l-1}e^{2\pi i j\theta}/l|^2\in[0,1]$. Uniformly in
$l,\theta$, with $\|\theta\|$ the distance to the nearest integer,
\[
 1-\widehat K_l(\theta)\asymp \min(1,l^2\|\theta\|^2).
\]
For $\|\theta\|\le1/(2l)$ take the expectation of
$1-\cos(2\pi(X-Y)\theta)$ and use
$\mathbb E(X-Y)^2=(l^2-1)/6$. On the remaining arc the coefficient
is at most $(l\sin(\pi/(2l)))^{-2}\le1/2$ by the geometric series
formula.

Set $v=q^2+q+1$, $d=q+1$, $P=\sqrt q$, $a=\lfloor q/2\rfloor$,
$T=\lfloor q^{7/6}\rfloor$ and $E=c_0 q^{1/6}$ for a sufficiently
small absolute $c_0>0$. Define
\[
 w(x)=\frac{d-P}{v}+(P+E)K_a(x)-E K_T(x).
\]
Its total is $d$. It is nonnegative because $E/T\le(d-P)/v$,
and it is at most $(d-P)/v+(P+E)/a<1$ for large $q$.
The comparison of the two Fourier deficits gives
$1-\widehat K_T\le C(T/a)^2(1-\widehat K_a)$.
Since $CE(T/a)^2\le P$, at every nonzero frequency the real value
$(P+E)\widehat K_a-E\widehat K_T$ is at most $P$ and at least
$-E\ge-P$. Finally a $q$-arc containing the support of $K_a$ has
mass at least $P+E-Eq/T\ge P+E/2$. The weights are fractional.
To improve the exponent for the classical sets requires additional
structure of their indicator functions.
\end{proof}

\section{Prime gaps and stability near a Singer model}

Let $h(N)$ be the largest cardinality of a Sidon subset of $[1,N]\cap\Z$.
Here Sidon means that all positive differences are distinct, equivalently
that unordered two-term sums, including doubled elements, are distinct.
Erd\H os problem 30 asks whether $|h(N)-\sqrt N|=O_\varepsilon(N^\varepsilon)$
for every $\varepsilon>0$. We study the lower bound obtained by cutting one
Singer perfect difference set to length $N$. The distribution estimate below
is a specialization of the finite-group incidence principle in
\cite[Theorem 2.1]{singer-windows:cilleruelo}.

\subsection*{The lower bound for every length}

Write $x=\sqrt N$, and let $\PP$ be the set of prime powers, including primes.
For $q\in\PP$, Singer's construction \cite{singer-windows:singer} gives $k=q+1$ residues
$D\subset\Z/v\Z$, where $v=q^2+q+1$. Every nonzero residue occurs exactly
once among the ordered differences of $D$. Consequently, the integer
representatives of $D$ in any single cyclic interval of at most $v$
consecutive residues form a Sidon set after the interval is unwrapped.

If $p$ is a prime with $x-1-(x-1)^\theta\le p\le x-1$, then
$p^2+p+1\le N$ for $x\ge 1$. Unwrapping gives
\[
  h(N)\ge p+1\ge x-(x-1)^\theta.
\]
Li's November 2026 preprint \cite[Theorem 3]{singer-windows:li} gives such a prime
for every sufficiently large $x$, with $\theta=0.52-c$ for some computable
$c>0$. Thus this input yields $h(N)\ge\sqrt N-O(N^{0.26-c/2})$ for every
sufficiently large $N$. The earlier exponent $0.2625$ from the
Baker--Harman--Pintz estimate is recorded in Ruzsa's survey \cite{singer-windows:ruzsa}.
Li's theorem is cited as a preprint and gives no numerical value for $c$
in its statement.

On a set of lengths of density one, the same construction gives a
smaller one-sided error. Specifically, the prime estimate in
Li's separate preprint \cite[Theorem 1.1]{singer-windows:lialmost} implies that for
fixed $\varepsilon,B>0$,
\[
 h(N)\ge\sqrt N-O_\varepsilon(N^{1/48+\varepsilon})
\]
for all but $O_{\varepsilon,B}(X/(\log X)^B)$ integers $N\in[X,2X]$.
Indeed put $m=\lfloor\sqrt N\rfloor-1$. Except for
$O_{\varepsilon,B}(\sqrt X/(\log X)^B)$ values of $m$ in the
resulting range there is a prime
$m-m^{1/24+2\varepsilon}\le p\le m$. One may decrease $\varepsilon$
in the input theorem when necessary. Then $p^2+p+1\le N$ and
$p+1\ge\sqrt N-1-m^{1/24+2\varepsilon}$. Each exceptional $m$ accounts
for at most $2m+3=O(\sqrt X)$ values of $N$.

\subsection*{The range covered by cutting a single set}

For each $q$, let $W_q(N)$ be the largest number of points of an affine
image $aD+b$, with $a$ a unit modulo $v$, in an arc of $\min(N,v)$
consecutive residues. The inequalities below hold for every choice of
cyclic perfect difference set of these parameters. Put
\begin{align*}
  S(N)&=\max_{q\in\PP\cap[x/2,2x]} W_q(N),\\
  w&=\min_{q\in\PP\cap[x/2,2x]}
  \begin{cases}x-q,&q\le x,\\ x-x^2/q,&q\ge x.\end{cases}
\end{align*}
For large $N$ this range is nonempty. Deleting additional points within
the arc can only decrease its cardinality.

\begin{theorem}\label{singer-windows:thm:main}
There is an absolute constant $C$ such that for every sufficiently large
integer $N$,
\[
  x-w-1\ \le\ S(N)\ \le\ x-w+C\bigl(\sqrt x+(xw)^{1/3}\bigr).
\]
In particular, if a sequence of lengths has
$d=\operatorname{dist}(x,\PP)$ with $d/\sqrt x\to\infty$, then along that sequence
\[
       x-S(N)=(1+o(1))d.
\]
\end{theorem}

\begin{lemma}\label{singer-windows:lem:window}
If $J$ consists of $H$ consecutive residues with $1\le H\le v$, and
$r,s$ are positive integers with $r+s-1=H$, then
\[
 |D\cap J|\ \ge\ \frac{ks}{v}-\sqrt{\frac{qs}{r}}.
\]
For $q\le H\le v$ this implies the absolute estimate
\[
 |D\cap J|\ \ge\ \frac{kH}{v}-O\bigl(\sqrt q+H^{1/3}\bigr).
\]
\end{lemma}

\begin{proof}
The unnormalized Fourier transform of $\ind_D$ at every nontrivial
character has absolute value $\sqrt{k-1}=\sqrt q$, by the perfect
difference property and character orthogonality. Translate two arcs
$I_r,I_s$ of lengths $r,s$ so their sum is $J$. The function
$f=(\ind_{I_r}*\ind_{I_s})/r$, with unnormalized convolution, satisfies
$0\le f\le\ind_J$ and $\sum f=s$. By Fourier inversion, Cauchy--Schwarz
and Parseval,
\[
 \left|\sum_{z\in D}f(z)-\frac{ks}{v}\right|
 \le \frac{\sqrt q}{rv}
      \left(\sum_\chi |\widehat{\ind_{I_r}}(\chi)|^2\right)^{1/2}
      \left(\sum_\chi |\widehat{\ind_{I_s}}(\chi)|^2\right)^{1/2}
 =\sqrt{qs/r}.
\]
This estimate is invariant under replacing $D$ by a unit dilation and
translation. To compare with $kH/v$, the error to minimize is at most
$r/q+\sqrt{qH/r}$ since $k/v<1/q$. If $H\le 4q^{3/2}$, take
$r=\lceil H/2\rceil$ to get $O(\sqrt q)$. If $H>4q^{3/2}$, take
$r=\lceil qH^{1/3}\rceil$, which lies between $1$ and $H$, to get
$O(H^{1/3})$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{singer-windows:thm:main}]
For $q\le x$, either the whole set fits, or averaging the translates of
an $N$-arc gives $W_q(N)\ge kN/v\ge kq^2/v=q-q/v>q-1$.
Integrality gives $q\le W_q(N)\le q+1$ in both cases.
For $q\ge x$, the mean count is $kN/v$, which lies between
$x^2/q-1$ and $x^2/q$, since $k/v=1/q-1/(qv)$. Taking an arc
with at least its mean proves the lower bound.

For the upper bound, suppose $x\le q\le 2x$ and write
$u=x-x^2/q\ge w$. The complementary arc has length
$H=q^2+q+1-x^2\ge q$ and $H=O(x(u+1))$, since
$q-x=qu/x\le2u$. Lemma \ref{singer-windows:lem:window} applied there gives
\[
 W_q(N)\le \frac{kN}{v}+O(\sqrt q+H^{1/3})
 \le x-u+C_0\bigl(\sqrt x+(xu)^{1/3}\bigr)
\]
for an absolute $C_0$. Write $u=w+t$. Subadditivity of the cube root
and $\sup_{t\ge0}\{-t+C_0(xt)^{1/3}\}=O(\sqrt x)$ give the stated
bound. For $q\le x$ it follows directly from $W_q(N)\le q+1$.

The first part of this note gives $d=o(x)$, so a nearest prime power is
in the indicated range, and $w\le d$. If $q\ge x$ attains $w$, set
$\delta=q-x$. Then $w=x\delta/q\ge\delta/2$, whence
$\delta\le2d$ and
$w=\delta-\delta^2/q\ge d-4d^2/x$. A minimizer below $x$ gives
$w\ge d$. Therefore $w=d+O(d^2/x)$. Under the stated hypothesis both
$\sqrt x$ and $(xd)^{1/3}$ are $o(d)$, proving the formula.
\end{proof}

The implication for the conjectured lower bound is restricted to these
constructions. If $S(N)\ge x-O(N^\varepsilon)$ for every sufficiently
large $N$ for some fixed $\varepsilon<1/4$, then
$\operatorname{dist}(\sqrt N,\PP)=O(N^{1/4})$. Otherwise a subsequence
would satisfy the last assertion of Theorem \ref{singer-windows:thm:main} and contradict
this lower bound. Replacing $N$ by the nearest integer to $y^2$ gives
$\operatorname{dist}(y,\PP)=O(\sqrt y)$ for every sufficiently large real
$y$. The existence of a sequence with $d/\sqrt x\to\infty$ is a separate
question. The unrestricted function $h$ also allows sets outside this
one-window family, including ones that do not come from cyclic difference sets.

\subsection*{Arbitrary integer representatives}

Let $S_{\rm rep}(N)$ be the maximum size of an integer Sidon set in
$[1,N]$ whose reduction modulo $v=q^2+q+1$ is contained in an affine
Singer set for some $q\le N/256$. Any number of representatives of an
allowed residue is permitted.

\begin{theorem}\label{singer-windows:thm:all-lifts}
For all sufficiently large $N$,
\[
 S(N)\le S_{\rm rep}(N)\le S(N)+1.
\]
In particular, the asymptotic $x-S_{\rm rep}(N)\sim d$ holds under
the prime-power gap hypothesis of Theorem~\ref{singer-windows:thm:main}.
\end{theorem}

\begin{proof}
If $K$ points occupy residues in a set of size $k=q+1$, write $n_b$
for their multiplicities. Every same-residue pair uses a distinct
positive multiple of $v$. With $L=\lfloor(N-1)/v\rfloor$ this gives
\[
 \sum_b\binom{n_b}{2}\le L,\qquad K\le k+L,\qquad
 K^2\le k(K+2L).
\]
The second bound uses $n_b\le1+\binom{n_b}{2}$ and the last uses
Cauchy--Schwarz. In particular $K\le k+\sqrt{2kN/v}$.
For $2\le q\le\sqrt x$ this gives
$K/x\le\sqrt{6/7}+o(1)$, using $(q+1)/v\le3/7$.
For $\sqrt x<q<x/2$ it gives $K/x\le1/2+o(1)$.
For $x/2\le q\le0.9x$ the bound $L\le3$ gives $K\le0.9x+4$.
All these bounds are below $S(N)$ for large $N$, since
$S(N)\ge x-o(x)$.

If $0.9x<q\le2x$ and $N\le v$, the integer set is contained in
a single lifted arc. If $N>v$, then $L\le1$ and the entire set of
$k$ residues fits in one arc, giving $K\le S(N)+1$.
For $2x<q\le N/256$ use a convolution majorant for the $N$-arc.
Take intervals of lengths $r=\lceil N/16\rceil$ and $s=N+r-1$,
divide their convolution by $r$, and align its length-$N$ plateau
with the arc. As in Lemma~\ref{singer-windows:lem:window}, Cauchy--Schwarz gives
\[
 K\le ks/v+\sqrt{qs/r}
 \le(17/32+\sqrt{17}/16)x<0.8x.
\]
The defining orders of $S(N)$ lie below $N/256$ for large $N$,
which proves the lower inequality.
\end{proof}

For a fixed modular Sidon set of $k$ residues, the maximum over
translations and lifts is exactly $k+1$ whenever $v<N\le2v$.
Translate one residue to zero in $[0,v-1]$, and adjoin $v$. Reducing
an equality of pair sums modulo $v$ identifies the unordered pair
of residues. Only zero has two representatives, and each possible
number of replacements of $0$ by $v$ gives a different sum. Thus
the lifted set is Sidon and fits in $N$ sites. The inequality
$K\le k+L$ proves optimality. In particular, along Singer parameters,
$h(q^2+q+2)\ge q+2$ and $(q+2)-\sqrt{q^2+q+2}\to3/2$.

\subsection*{Changing a dense cyclic model near the end of its period}

Let $D_0\subset[0,v-1]$ be the ordinary representatives of a cyclic
perfect difference set, with $|D_0|=k$ and $v=k^2-k+1$. An affine image
is allowed throughout. A
\href{https://itsdavis.com/solved-conjectures/docs/erdos-kruckeberg-research/}{research
note on the Erd\H os--Kr\"uckeberg conjecture} gives a stronger
in-period deletion fraction of $1/8-o(1)$ for the three classical
finite-field constructions using character sums for the two summands.
The following estimates use only the defining property of a cyclic
perfect difference set, and also cover points beyond the period.

\begin{theorem}\label{singer-windows:thm:overlap}
Let $b\in[0,v-1]\setminus D_0$, and let $A$ be any integer Sidon set.
Uniformly in $D_0$ and $b$, as $k\to\infty$,
\begin{align*}
 b\in A &\ \Longrightarrow\
 |D_0\setminus A|\ge (1/20-o(1))k,\\
 v+b\in A &\ \Longrightarrow\
 |D_0\setminus A|\ge (1/16-b/(4v)-o(1))k .
\end{align*}
Consequently, along any sequence with $v\le N\le9v/8$,
$A\subseteq[0,N-1]$, and
$\limsup |D_0\setminus A|/k<1/32$, one has
$|A|\le k+1\le\sqrt N+O(1)$ for all sufficiently large members.
\end{theorem}

\begin{proof}
For each $x\in D_0$ the nonzero residue $b-x$ has a unique
representation $y-z$ with $y,z\in D_0$. Uniformly choose $x$ and
write $X=x/v$, $Y=y/v$, $Z=z/v$, $B=b/v$. Interchanging $x,y$
permutes the $k$ ordered triples, so $X,Y$ have the same law.
Any fixed $z$ occurs at most twice because the modular unordered sum
$x+y=b+z\bmod v$ is unique. The interval discrepancy of $X$ from
uniform measure on $[0,1]$ is $O(k^{-1/2}\log v)=o(1)$: by the
perfect difference identity its nonprincipal Fourier coefficients
before normalization have modulus $\sqrt{k-1}$, and the normalized
Fourier $\ell^1$ norm of an interval indicator is $O(\log v)$ by the
geometric series bound. All errors below are uniform in $b$.

It follows that $\mathbb E X=\mathbb E Y=1/2+o(1)$ and
$\mathbb E Z\le3/4+o(1)$, by integrating
$\mathbb P(Z>u)\le\min(1,2(1-u)+o(1))$.
Let $P_-,P_0,P_+$ be the probabilities that
$X+Y-Z-B$ equals $-1,0,1$, respectively. Then
\[
 P_+-P_-=\mathbb E(X+Y-Z-B)\ge1/4-B-o(1).
\]

Let $\alpha=P_-$, normalizing sums over any subfamily by the full $k$.
On the minus triples, $1-Z=B-X-Y$. Each first summand occurs at most
once, so the mass of these triples with $X\le s$ is at most $s+o(1)$.
Integrating the lower tail bound $\alpha-s-o(1)$ for $X>s$ over
$0\le s\le\alpha$ shows that their normalized sum of $X$ is at least
$\alpha^2/2-o(1)$; the same holds for $Y$. Their mass with
$1-Z\le s$ is at most $2s+o(1)$ by the multiplicity bound on $z$.
Thus their normalized sum of $1-Z$ is at least $\alpha^2/4-o(1)$.
The displayed relation between coordinates gives
\[
 \alpha^2/4-o(1)\le B\alpha-\alpha^2+o(1),\qquad
 P_-\le4B/5+o(1).
\]
The second inequality is uniform, by solving the quadratic for
$\alpha$. Reflecting all four coordinates $X,Y,Z,B$ across $1/2$
reverses the sign of $X+Y-Z-B$, giving $P_+\le4(1-B)/5+o(1)$.
Subtracting from one yields $P_0\ge1/5-o(1)$.

An ordered triple counted by $P_0$ satisfies $x+y=z+b$ over the
integers; one counted by $P_+$ satisfies $x+y=z+(v+b)$. If its
corresponding outside point is included in $A$, at least one of
$x,y,z$ must be discarded. A discarded element destroys at most four
ordered triples, once in each summand position and at most twice as
$z$. This proves both deletion bounds. Under the final hypotheses an
occupied residue outside $D_0$ would give one of these contradictions,
since an exterior point has $b/v\le1/8$. All points thus lie above
the $k$ permitted residues, and at most one positive difference can
be a multiple of $v$ in $[0,N-1]$ for large $v$. This gives $|A|\le k+1$.
\end{proof}

\begin{theorem}\label{singer-windows:thm:near-modular-overlap}
Let $D\subseteq\Z/v\Z$ be any modular Sidon set with
$k=|D|=(1+o(1))\sqrt v$ as $v\to\infty$, and let $D_0$ be its
representatives in $[0,v-1]$. Write $t=v-1-k(k-1)$ for its number
of missing nonzero modular differences. Fix $0<\eta<1/32$.
If $v\le N\le9v/8$ and an integer Sidon set $A\subseteq[0,N-1]$
satisfies $|D_0\setminus A|\le(1/32-\eta)k$, then for all
sufficiently large members of the sequence,
\[
 |A|\le k+1+\frac{2t}{\eta^2 k}
 \le\sqrt N+O_\eta\!\left(1+(\sqrt v-k)_+\right).
\]
In particular, if $(\sqrt v-k)_+=O_\varepsilon(v^\varepsilon)$
for every $\varepsilon>0$, the conjectured upper error holds for
all integer sets satisfying these overlap and length hypotheses.
\end{theorem}

\begin{proof}
Write $\mathcal H$ for the missing residues. For each nonprincipal
character, the difference identity gives
$|\widehat{1_D}(\chi)|^2=k-1-\sum_{h\in\mathcal H}\chi(h)\le k+t$.
Since $t=o(k^2)$, the Fourier coefficients of the normalized
empirical measure on $D_0/v$ vanish asymptotically at each fixed
nonzero frequency. The interval discrepancy tends to zero: apply
the Erd\H os--Tur\'an discrepancy inequality with a fixed frequency
cutoff, then let the cutoff tend to infinity.

For a residue $b\notin D$ define $m_b=|(b-D)\cap\mathcal H|$.
There are $k-m_b$ triples $(x,y,z)$ in the preceding proof.
Continue to normalize all sums by $k$. The estimates
$P_-\le4B/5+o(1)$ and $P_+\le4(1-B)/5+o(1)$ still hold,
since they use only upper bounds on the mass of each interval.
Consequently
\begin{equation}\label{singer-windows:eq:middle-mass}
 P_0\ge 1/5-m_b/k-o(1).
\end{equation}
Suppose $m_b\le\eta k$.
For the exterior lift, the normalized sum of $X+Y$ is at least
$1-2\eta-o(1)$ and that of $Z$ is still at most $3/4+o(1)$.
As $B\le1/8$ for an exterior point, this gives at least
$(1/8-2\eta-o(1))k$ exterior triples. In both cases dividing by
four would violate the deletion hypothesis for large $v$.
The estimates are uniform in $b$ by interval discrepancy.

It remains to count residues with $m_b>\eta k$. If $t=0$ there are
none. Otherwise let $\mathcal B$ be their set, $s=|\mathcal B|$,
and let $n_h$ count how many translates $b-D$, $b\in\mathcal B$,
contain a given $h\in\mathcal H$. Two distinct translates intersect
in at most one point by the modular Sidon property. Thus
\[
 \frac{s^2\eta^2 k^2}{t}
 \le \frac{(\sum_h n_h)^2}{t}
 \le \sum_h n_h^2
 \le sk+s(s-1).
\]
Because $t=o(k^2)$ this implies $s\le 2t/(\eta^2 k)$ for large $v$.
Every point of $A$ lies above $D\cup\mathcal B$. The entire interval
permits only one distinct positive multiple of $v$ as a difference,
so at most one residue can have an extra representative.
Finally $t/k=(\sqrt v-k)(1+\sqrt v/k)+1-1/k$, and
$k(k-1)\le v-1$ gives $k\le\sqrt v+1$. This proves both bounds.
\end{proof}

\begin{corollary}\label{singer-windows:cor:ternary-overlap}
Suppose $v\le N=(1+o(1))v$ and $D\subseteq\Z/v\Z$ is modular Sidon
with $d=|D|\sim\sqrt v$. Let $A\subseteq[0,N-1]$ be integer Sidon of
size $k\sim\sqrt N$. Suppose there is a subset $A_0\subseteq A$ of
size $k-o(k)$ and an injection $\phi:A_0\to D$ that breaks $o(k^4)$
ordered equalities of three-term sums. Then
\[
 |A|\le\sqrt N+O\bigl(1+(\sqrt v-d)_+\bigr).
\]
For perfect $D$ the stronger bound $|A|\le d+1$ holds eventually.
\end{corollary}

\begin{proof}
The three-term rigidity theorem of the preceding research note applies
to $A_0$, whose size is still asymptotic to $\sqrt N$. It gives an
affine map $b+ag$ in $\Z/v\Z$ agreeing with $\phi$ except on $o(k)$
points. If $g$ were a nonunit, its cyclic subgroup would have order
at most $v/2$. The agreeing images of the injection are Sidon within
one coset and would number at most $\sqrt{v/2}+1$, a contradiction.
Apply the inverse affine automorphism to $D$. The transformed model
contains the residues of $k-o(k)$ points of $A$. There are $o(k)$
points in $A\cap[v,N-1]$: their distinct positive differences give a
bound of $1+\sqrt{2(N-v)}$ when the interval is nonempty.
Consequently $A$ contains $d-o(d)$ standard representatives of the
transformed model. Theorem~\ref{singer-windows:thm:near-modular-overlap} with any fixed
$0<\eta<1/32$ proves the bound, including its perfect case.
\end{proof}

\begin{corollary}\label{singer-windows:cor:deletion-multiple}
For an arbitrary integer Sidon set $A\subset[0,N-1]$, let $r_N(A)$ be
the fewest elements one must delete to obtain a Sidon set modulo $N$.
Along every sequence with $u=|A|-\sqrt N\to\infty$,
\[
 \liminf \frac{r_N(A)}u\ \ge\ \frac54 .
\]
\end{corollary}

\begin{proof}
Write $r=r_N(A)$ and choose a largest modular Sidon subset
$D_0\subseteq A$, of size $d=|A|-r$. The modular pair bound gives
$r\ge u-1$. It suffices to consider subsequences with $r=O(u)$.
The classical upper bound $u=O(N^{1/4})$ then implies
$r=o(d)$ and $d\sim\sqrt N$. In particular the discrepancy
estimate in the preceding theorem applies to $D_0$.

For every $b\in A\setminus D_0$ there is no middle triple from
$D_0$, since $A$ is integer Sidon. Thus \eqref{singer-windows:eq:middle-mass}
gives $m_b\ge(1/5-o(1))d$ uniformly. Write
$\mathcal B=A\setminus D_0$, and $t=N-1-d(d-1)$ for the size of
the symmetric set $\mathcal H$. Let
$U=(\mathcal B-D)\cap\mathcal H$ in $\Z/N\Z$.
Distinct translates $b-D$ intersect in at most one point, so
$|U|\ge(1/5-o(1))dr-\binom r2$. Also $|U\cap(-U)|\le2r^2$:
each point in this intersection gives
$b-x=y-b'$ with $b,b'\in\mathcal B$ and $x,y\in D$.
Given $b,b'$, the modular sum $x+y=b+b'$ has at most two ordered
representations in $D$. Since $U\cup(-U)\subseteq\mathcal H$, this gives
$t\ge(2/5-o(1))dr-O(r^2)$. On the other hand
$t=2d(r-u)+(r-u)^2+d-1$. Divide by $dr$ and use
$r\to\infty$, $r=o(d)$ and $u\le r+1$ to obtain
$2(1-u/r)\ge2/5-o(1)$ and hence the stated ratio.
\end{proof}

\section{Cuts and gaps of cyclic perfect difference sets}

Let $k\ge3$ and $v=k^2-k+1$. Take $D\subset\Z/v\Z$ such that every
nonzero residue occurs exactly once as an ordered difference in $D-D$.
Then $|D|=k$. Every unit multiple and translate of $D$ has the same
property. All estimates below apply to each of these images. For $k=q+1$
with $q$ a prime power, Singer's construction gives such a set
\cite{cuts:singer-cut}. Write $X_L(t)=|D\cap(t+[0,L-1])|$ for $1\le L\le v$,
and $X_0(t)=0$. Unwrap each interval at its left endpoint. Its points
then form a Sidon set in an interval of $L$ consecutive integers,
since equality of two positive differences implies equality modulo $v$.

\subsection{Which cuts can give a positive excess?}

Delete an interval of $H$ consecutive residues containing $r$ points.
The remaining interval has length $N=v-H$ and contains $k-r$ points.
For $N\ge1$ the exact excess is
\[
 k-r-\sqrt N
 =\frac{H-2kr+r^2+k-1}{k-r+\sqrt N}.
\]
In particular, when $H=o(v)$ and $H/k\to\infty$, a positive excess
requires $r\le(1/2+o(1))H/k$. Indeed
$r<k-\sqrt{v-H}=(H+k-1)/(k+\sqrt{v-H})$.
The mean number removed by a uniformly translated cut is $kH/v$.

\begin{theorem}\label{cuts:thm:range}
If $1024k\le N\le v-32k^{3/2}$, then $X_N(t)\le\sqrt N$ for every $t$.
\end{theorem}

\begin{proof}
Write $G=\Z/v\Z$. With the unnormalized Fourier transform, the
difference hypothesis gives $|\widehat{1_D}(\xi)|=\sqrt{k-1}$ at
each nonzero frequency: the transform of $1_D*1_{-D}$ there is $k-1$.
For intervals $U,V$ of lengths $u,m$, respectively, take
$f=1_U*1_V/m$. Fourier inversion and Cauchy--Schwarz give
\[
 \left|\sum_{x\in D}f(x)-ku/v\right|
 \le \frac{\sqrt{k-1}}{vm}
       \sum_{\xi\in G}|\widehat{1_U}(\xi)\widehat{1_V}(\xi)|
 \le \sqrt{k-1}\sqrt{u/m}.
\]
For $N\le v/2$ set $m=\lceil N/16\rceil$ and $u=N+m-1$.
The interval convolution has a plateau of length $u-m+1=N$ on which
$f=1$ and is nonnegative elsewhere. Translate this plateau to the given
arc. The mean term is at most
$(17/16)(3/\sqrt{14})\sqrt N$, since $k/\sqrt v\le3/\sqrt7$ for $k\ge3$.
The error is at most $\sqrt{17k}\le(\sqrt{17}/32)\sqrt N$.
The two coefficients sum to less than one.

For $N\ge v/2$ put $H=v-N$, $m=\lceil H/4\rceil$ and $u=H-m+1$.
Here $0\le f\le1$ and the support can be placed inside the deleted
arc. Thus $r\ge 3H/(4k)-2\sqrt k$, since $u\ge3H/4$, $u/m\le4$
and $v\le k^2$. On the other hand,
\[
 k-\sqrt{v-H}=\frac{H+k-1}{k+\sqrt{v-H}}
 \le \frac{H/k+1}{1+\sqrt{7/18}} < 0.62(H/k+1).
\]
For $H\ge32k^{3/2}$ this is at most $3H/(4k)-2\sqrt k$.
\end{proof}

\subsection{A conditional higher-moment criterion}

\begin{proposition}\label{cuts:prop:mom}
Fix a real $p>2$. Suppose a family of such sets, with $k$ unbounded,
satisfies for all its members and all integers $1\le L\le v/2$
\[
 \frac1v\sum_{t\in\Z/v\Z}|X_L(t)-kL/v|^{2p}
       \le C_p(1+L/k)^p.
 \tag{1}
\]
Uniformly for every $1\le N\le v$ and $t$, one has
$X_N(t)-\sqrt N\ll_{p,C_p}k^{2/p}$.
\end{proposition}

\begin{proof}
Every individual deviation on the left of (1) is bounded in absolute
value by $B=C_p^{1/(2p)}k^{1/p}\sqrt{1+L/k}$.
If $N=L\le v/2$, then
$kN/v\le(3/\sqrt{14})\sqrt N$, where $3/\sqrt{14}<1$.
The part of $B$ proportional to $\sqrt N$ has coefficient at most
$C_p^{1/(2p)}k^{1/p-1/2}$, which tends to zero. This proves the
stronger $O_{p,C_p}(k^{1/p})$ bound in this range.

For $N>v/2$ take $L=v-N$ and put $x=L/k$. The complementary arc has
at least $kL/v-B$ points (also valid at $L=0$). Since $kL/v\ge x$,
\[
 X_N(t)-\sqrt N\le 0.62-0.38 x+
 C_p^{1/(2p)}k^{1/p}(1+\sqrt{x}).
\]
Maximizing the quadratic in $\sqrt{x}$ gives the asserted bound.
\end{proof}

If (1) holds at every fixed $p>2$, the positive excess of all cuts
is $O_\epsilon(k^\epsilon)$ for every $\epsilon>0$. For a family
with $N\ge k^\delta$ for a fixed $\delta>0$, this also gives
$O_\epsilon(N^\epsilon)$ by changing the choice of $p$.
For cuts with $N=k^{o(1)}$ the latter conclusion would require
additional control at the scale $N$. The all-orders estimate (1)
is a hypothesis. The exact second moment alone is insensitive to
substantial changes in gap lengths. For example, $\{0,1,3,9\}$ and
its double $\{0,2,5,6\}$ in $\Z/13\Z$ have identical difference
counts at every residue, while their largest cyclic steps are 6 and 7.

\subsection{A strict lower bound for the largest step}

The relation between large cyclic gaps and a positive constant excess for
Sidon sets has been discussed, for example, by Banakh and Lucia
\cite{cuts:mo}. Cilleruelo \cite{cuts:cil} studies gaps of dense Sidon sets.
For increasing real sequences with mean gap one and Poisson pair
correlations, Altman and Chase \cite[Theorem~1]{cuts:ac} proved a lower
bound strictly above $3/2+10^{-9}$ on the limsup of consecutive gaps.
We give a direct finite-rank argument for the qualitative strict
inequality, then transfer their explicit bound.

\begin{theorem}\label{cuts:thm:gap}
There exist absolute $\eta>0$ and $k_0$ such that the largest cyclic
step $G(D)$ between consecutive points of every cyclic perfect
difference set with $k\ge k_0$ satisfies $G(D)\ge(3/2+\eta)k$.
\end{theorem}

\begin{proof}
Order the integer representatives $a_0<\cdots<a_{k-1}$ and extend by
$a_{j+k}=a_j+v$. All the $k$ steps are distinct positive integers
with sum $v$, so
$G(D)\ge v/k+(k-1)/2=(3/2)k-3/2+1/k$.
If the theorem fails, there is a sequence with $k\to\infty$ and
$G(D)/k\to3/2$. Take a uniform random index $i$ modulo $k$.
The vector of seven consecutive steps starting at $a_i$, divided
by $k$, is bounded. Pass to a subsequence on which its law converges
weakly, and write the limit vector as $(g_1,\ldots,g_7)$.

Let $\nu_h$ be the law of $S_h=g_1+\cdots+g_h$ for $1\le h\le7$.
By cyclic stationarity this is also the law of a sum of $h$
consecutive coordinates at any admissible starting position.
Boundedness and $\E[(a_{i+h}-a_i)/k]=hv/k^2$ give $\E S_h=h$.
The sum of the measures $\nu_1+\cdots+\nu_7$ is dominated by
Lebesgue measure. Indeed, the integer spans
$a_{i+h}-a_i$ for these ranks and all $i$ are distinct when $k>7$.
For any nonnegative continuous compactly supported test function
$f$, the sum of the seven finite expectations is at most
$k^{-1}\sum_{j\in\Z}f(j/k)$, which tends to $\int f$.

The measure $\nu_1$ has density at most one, support in $[0,3/2]$,
and mean one. This is the maximal possible mean: the unique maximizing
measure is uniform on $[1/2,3/2]$, by placing all mass as far to
the right as the density cap permits. Inductively, suppose
$S_{h-1}$ is uniform on $[h-3/2,h-1/2]$. Since $g_h\ge1/2$
almost surely, $S_h\ge h-1$. The preceding law saturates the
density budget on $[h-1,h-1/2]$, so $S_h\ge h-1/2$ almost surely.
The least mean of a probability density bounded by one on this
half-line is $h$, attained uniquely by the uniform law on
$[h-1/2,h+1/2]$. This determines all seven laws.

Put $Y_0=0$, $Y_j=S_j-j$ and $t=3\pi$. For $0\le a<b\le7$,
$Y_b-Y_a$ is uniform on $[-1/2,1/2]$. Hence
\[
 0\le\E\left|\sum_{j=0}^7 e^{itY_j}\right|^2
 =8+56\int_{-1/2}^{1/2}\cos(3\pi u)\,du
 =8-\frac{112}{3\pi}<0.
\]
The contradiction proves the uniform strict improvement.
\end{proof}

\begin{proposition}[Integer rulers]
There exist $\delta,\eta>0$ and $k_0$ such that every integer Sidon set
$a_0<\cdots<a_{k-1}$ with $k\ge k_0$ and
$|\diam(A)/k^2-1|\le\delta$ has an internal step at least
$(3/2+\eta)k$.
\end{proposition}

\begin{proof}
Failure gives a sequence for which $\diam(A)/k^2\to1$ and the maximum
step $G$ satisfies $G/k\le3/2+o(1)$. Choose the starting index uniformly
from $0,\ldots,k-8$. Every fixed rank $h\le7$ still has limiting
normalized mean $h$: the sum of its spans is $h\diam(A)+O(G)$ because
all but a bounded number of boundary steps occur exactly $h$ times.
Shifting the starting index by at most seven changes each empirical law
by $O(1/k)$ in total variation. In the limit, shifted sums of equal
rank therefore have the same law. The positive integer differences
are all distinct across the seven ranks, giving the same domination
by Lebesgue measure. The density saturation argument and final
nonnegative square in Theorem~\ref{cuts:thm:gap} now give the contradiction.
\end{proof}

\begin{proposition}[Transfer of Altman--Chase]\label{cuts:prop:ac}
Along any sequence of cyclic perfect difference sets with $k\to\infty$,
$\liminf G(D)/k>3/2+10^{-9}$.
\end{proposition}

\begin{proof}
If the bound fails, take a subsequence $D_j$ with increasing sizes $k_j$
on which $G(D_j)/k_j$ tends to a finite $c\le3/2+10^{-9}$.
Divide each cyclic step by $k_j$ and denote the resulting word of
$k_j$ positive steps by $W_j$. Its period length on the real line is
$P_j=v_j/k_j\to\infty$ and its mean step is $v_j/k_j^2\to1$.

For any fixed bounded interval $I\subset[0,\infty)$ and
$P_j>\sup I$, the number of positive differences in $I$ starting at
one of the $k_j$ points of a period of the infinite periodic extension
is exactly $\#\{d\in\mathbb Z_{>0}:d/k_j\in I\}$. This follows from
the perfect difference property at every $0<d<v_j$.
Dividing by $k_j$ yields $|I|+O(1/k_j)$.

Concatenate finite blocks of repeated copies of the words $W_j$. Given
the full list of sizes, choose repetitions at stage $j-1$ so that the
number $n_j$ of preceding steps at entry to stage $j$ satisfies
$n_j\ge j\sum_{i\le j} k_i^2$ for $j\ge2$. Increasing partial sums
of the concatenated steps form an infinite sequence of real numbers.
For a prefix ending at stage $j$, compare the pair count to the sum of
the periodic counts over its complete periods. For all sufficiently
late stages a pair at distance in $I$ meets at most one junction and
its endpoints are within one period of the junction on each side.
The error there is $O((k_i+k_{i+1})^2)$, including the periodic pairs
displaced by that junction. The final incomplete period and its two
boundary pieces cost $O(k_j^2)$. Early stages contribute a fixed
error depending on $I$. The total error divided by the prefix length
is therefore $o(1)$. The mean error $O(1/k_i)$ from complete periods
also tends to zero upon averaging, since the number of terms from any
fixed set of initial stages is finite.
This proves Poisson pair correlations on positive distances; reflection
gives the negative distances as well. The same complete-period average
proves mean gap one, with at most $k_j$ unfinished steps of uniformly
bounded size. The limsup of gaps equals $c$, contrary to the theorem
of Altman and Chase.
\end{proof}

With $N=v-G(D)+1$ the complementary closed arc gives $k$ points in
$[1,N]$. Along Singer parameters $k\to\infty$, Theorem~\ref{cuts:thm:gap}
therefore gives a subsequence with
$k-\sqrt N\ge 5/4+\eta/2-o(1)$, since
$k^2-N=k+G(D)-2$ and $k+\sqrt N\le2k$.
The lower bound here has constant order.
Independently of the gap size, adding a second integer representative
of one residue at distance $v$ gives $k+1$ marks on $v+1$ sites,
with positive excess tending to $3/2$ along Singer parameters.

\section{Short windows of the classical finite-field sets}

Let $q=p^e$ be a prime power and $v=q^2+q+1$.
A classical Singer set consists of the exponents $n\pmod v$ for which
$\operatorname{Tr}_{\F_{q^3}/\F_q}(\beta\theta^n)=0$, where
$\beta\ne0$ and $\theta$ generates $\F_{q^3}^*/\F_q^*$. Replacing
$\theta$ by a generator power and absorbing a shift into $\beta$ includes
every unit dilation and translation. Write $W_q(N)$ for the maximum number
of points in an interval of $N$ consecutive residues, over all these
choices. Cutting such an interval produces an integer Sidon set.
We bound the size supplied by Singer, Bose--Chowla and Ruzsa sets when
$N$ is small compared to the field parameter.

\subsection{Putting a pattern on a curve}

Dividing the trace equation by $-\beta\theta^n$ gives
\[
 a x^n+b y^n=1,\qquad x=\theta^{q-1},\quad y=x^{q+1},
 \qquad ab\ne0 .
\]
All of $x,y,x/y$ have order $v$. Indeed, the map
$u\mapsto u^{q-1}$ on $\F_{q^3}^*$ has kernel $\F_q^*$ and
$\gcd(q,v)=\gcd(q+1,v)=1$. Moreover
$[\F_p(x):\F_p]=3e$: this degree divides $3e$, and any proper
divisor is at most $3e/2$, whereas the order $v$ is greater than
$p^{2e}$.

\begin{lemma}\label{short-windows:lem:curve}
Suppose $1\le N<v$, $3e>4N^2$, and a window contains at least three
points. Subtract its first occupied exponent from the occupied indices,
giving $0,d,n,\dots$ in $[0,N-1]$ with $0<d<n$. There is an absolutely
irreducible plane curve over $\overline{\F}_p$ through $(x,y)$ on
which, in the function field, every such index $j$ satisfies
\[
 A X^j+B Y^j=1,\qquad
 A=\frac{1-Y^d}{X^d-Y^d},\quad B=\frac{X^d-1}{X^d-Y^d}.
\]
Here $A,B,X,Y$ are nonzero and $(X,Y)$ has infinite order.
\end{lemma}

\begin{proof}
The shift changes only the two coefficients. Their values are
determined by the equations at $0,d$ because $x^d,y^d$ are distinct
and neither is one. For every remaining index $j$ the polynomial
\[
 F_j=(1-Y^d)X^j+(X^d-1)Y^j-(X^d-Y^d)
\]
vanishes at $(x,y)$. It is nonzero since $j>d>0$, and has degree
at most $2N$. The isolated common zeros of this family over
$\overline{\F}_p$ number at most $(2N)^2$. For this form of the plane
B\'ezout bound, divide out the greatest common divisor of the family,
and take two linear combinations of the quotients with no shared
irreducible factor. These exist over the infinite algebraic closure:
after choosing a nonzero combination, its finitely many factors
exclude only finitely many proper linear subspaces of coefficients.
A nonzero constant quotient gives no residual zeros.
Every isolated common zero lies in the residual intersection. The isolated
set is stable under the $p$-power map, while the orbit of $(x,y)$ has
size $3e$. Hence this point is on a common curve. The denominators and
numerators in the displayed formulas are nonzero at this point and thus
in the function field. At least one coordinate is nonconstant on the
curve, so $(X,Y)$ has infinite order.
\end{proof}

\begin{proposition}\label{short-windows:prop:kp}
Under $3e>4N^2$,
\[
 W_q(N)\le 1+31\cdot19^2(2+\log_p N).
\]
\end{proposition}
\begin{proof}
On the curve of Lemma~\ref{short-windows:lem:curve} put $U=(X,Y)$ and $V=(A,B)$.
The group $\Gamma=\langle U,V\rangle$ has rank at most two.
By Koymans and Pagano's Theorem~2, at most $31\cdot19^2$ solutions of
$z_1+z_2=1$ in $\Gamma$ lie outside $\Gamma^p$.
Every nontorsion solution is a $p^j$-th power of one of those
solutions: iterate $p$-th roots within $\Gamma$, which preserve the
unit equation by Frobenius and terminate in the free abelian quotient.
As $U$ has infinite order, a homomorphism
$\ell:\Gamma\to\Z$ can be chosen with $\ell(U)\ne0$. At most one
$VU^n$ is torsion. For a fixed initial solution $w$, the indices of its
powers among $VU^n$ satisfy
$\ell(V)+n\ell(U)=p^j\ell(w)$. If $\ell(w)=0$, this permits at most
one $n$. Otherwise $n=c+c'p^j$. For ordered exponents
$j_1<\cdots<j_t$, the first two distinct integer indices give
$|c'|p^{j_2}\ge1$; the span of the remaining indices is at least
$p^{t-2}-1$. An interval of length $N$ therefore meets this family at
most $2+\log_p N$ times. Windows with at most two points already
satisfy the asserted estimate. See
\href{https://arxiv.org/abs/1610.08377}{Koymans and Pagano}.
\end{proof}

\subsection{Residue classes in short Singer windows}

Write $q=p^e$ and $v=q^2+q+1$. A window of length $N$ consists of
$N$ consecutive integers. We count positions in any translate or unit
dilate of the Singer set of order $q$.

\begin{lemma}\label{short-windows:lem:rainbow-triple}
If $3e>4N^2$, a window contains at most one three-element subset whose
positions are pairwise distinct modulo $p$.
\end{lemma}

\begin{proof}
Let $\theta$ be the projective generator in the trace description,
$x=\theta^{q-1}$ and $y=x^{q+1}$. Each of $x,y,x/y$ has order $v$,
and $x$ has degree $3e$ over $\F_p$: it lies in $\F_{p^{3e}}$ and its
order exceeds $p^{3e/2}$. The hypothesis ensures $v>N$.
For any three marked positions $u,u+B,u+A$, where $0<B<A<N$,
the three rows $(x^i,y^i,1)$ for $i=0,B,A$ are linearly dependent.
Indeed shifting the trace equation to $u$ gives coefficients $a,b\ne0$
such that $a x^i+b y^i=1$ at those three indices.

Put $g=\gcd(A,B)$ and form the polynomial
\[
 T_{A,B}(X,Y,Z)=
 \frac{\det\!\begin{pmatrix}X^A&Y^A&Z^A\\X^B&Y^B&Z^B\\1&1&1\end{pmatrix}}
 {(X^g-Y^g)(Z^g-X^g)(Z^g-Y^g)}.
\]
For $p\nmid AB(A-B)$, the factorization proved by
\href{https://arxiv.org/pdf/0903.3192}{Monge, proof of Proposition~4.1,
Sections~4.2--4.5}, makes this quotient absolutely irreducible unless
$A=2B$, when it is constant. At $(x,y,1)$ its denominator is nonzero
by the three order conditions, so every triple with distinct residues
gives a nonconstant $T_{A,B}(X,Y,1)$ vanishing at $(x,y)$.
Dehomogenization preserves its irreducibility since $Z$ does not divide
the homogeneous polynomial.

The common point of two such plane curves brings along its $3e$
distinct Frobenius conjugates. Their degrees are at most $2N$, so
B\'ezout's theorem forces their defining polynomials to be associates.
We show that an associate determines $A,B$. The degree in $X$ is
$A-2g$, and the total degree is $A+B-3g$. For the latter assertion,
the homogeneous quotient is nonzero at $Z=0$ as a polynomial in
$X,Y$, since both the numerator and the denominator are nonzero there.
All exponent coordinates in the dehomogenized quotient are multiples
of $g$, by substituting $(X^g,Y^g,1)$ in $T_{A/g,B/g}$.
If $B>g$, the coefficient of the highest power of $X$ is, up to sign,
$(Y^B-1)/(Y^g-1)$, with consecutive exponents spaced by $g$.
If $A-B>g$, the specialization at $Y=0$ is, up to sign,
$X^{B-g}(X^{A-B}-1)/(X^g-1)$ and exhibits the same spacing.
At least one case holds for a nonconstant quotient. Thus $g$ is the
greatest common divisor of the nonzero differences between exponent
coordinates in the same variable across all pairs of monomials.
The two degrees now determine $A$ and $B$.

Consequently the two triples are translates of $\{0,B,A\}$.
Two distinct translates would repeat the nonzero difference $B$ in
the Singer set, contradicting its unique-difference property. As the
window has length below $v$, equality of their first positions modulo
$v$ also gives equality as integers.
\end{proof}

\begin{theorem}\label{short-windows:thm:frobenius-pattern}
If $3e>4N^2$, every length-$N$ window of an affine Singer set contains
at most $2+\lceil\log_p N\rceil$ points, and at most
$1+\lceil\log_2 N\rceil$ in characteristic two.
If $N\le p$ the bound is three in every characteristic.
\end{theorem}

\begin{proof}
In a window containing at least three marks, shift the first to zero
and apply Lemma~\ref{short-windows:lem:curve}. On the resulting irreducible curve
over $k=\overline{\F}_p$, write $X,Y$ for the coordinate functions and
$K=k(X,Y)$ for its function field. The identities
$aX^n+bY^n=1$ hold for all shifted marks, with $a,b,X,Y\in K^*$.
Indeed $a,b$ are obtained using the marks $0,d$ by division by
$X^d-Y^d$, and their numerators and denominator are all nonzero at
the original finite-field point of the curve.

Choose a separating transcendence element $t$ of $K/k$. The derivation
$D=d/dt$ of $k(t)$ extends to $K$, since $K/k(t)$ is finite separable.
At least one of $DX,DY$ is nonzero: otherwise $D$ would kill the
generators of $K/k$ and hence also $t$. Write $L(f)=Df/f$ for $f\in K^*$.
At every mark $n\equiv r\pmod p$, differentiation gives
\[
 (L(a)+r L(X))aX^n+(L(b)+r L(Y))bY^n=0.
\]
Two marks in one class give distinct pairs $(aX^n,bY^n)$, since a
nonconstant coordinate cannot be a root of unity. Both pairs have
coordinate sum one, so they are linearly
independent. A residue $r$ occurring twice must therefore satisfy
\[
 L(a)+rL(X)=L(b)+rL(Y)=0.
\]
At least one of $L(X),L(Y)$ is nonzero, so at most one $r$ qualifies.

By Lemma~\ref{short-windows:lem:rainbow-triple}, if three residue classes occur
then each contains just one mark and no fourth class occurs. Otherwise
there are at most two classes. In a window with at least four marks,
all but at most one therefore belong to a single class $r$.
The same conclusion holds in characteristic two already for three
marks by the preceding derivative argument.

The positions $i=r+pj$ in the chosen class give a new window in $j$
of length at most $\lceil N/p\rceil$. Its trace description replaces
$\theta$ by $\theta^p$ and multiplies the trace coefficient by
$\theta^r$. Since $p\nmid v$, this is again an affine Singer set of
the same order. The degree hypothesis remains valid at every step.
With $h=\lceil\log_p N\rceil$, at most $h$ steps reduce a window to
length one. For general $p$ an earlier terminal window of at most
three marks contributes at most $(h-1)+3$; in characteristic two a
terminal window of at most two contributes at most $(h-1)+2$.
If all $h$ steps are taken, the bound is $h+1$ in either case.
For $N\le p$ every position has a different residue, so the three-point
bound follows from Lemma~\ref{short-windows:lem:rainbow-triple}.
\end{proof}

\begin{proposition}\label{short-windows:prop:frobenius-lower}
For each prime power $q=p^e\ne4$, some affine Singer set has at least
$1+\lfloor\log_p N\rfloor$ marks in $[1,N]$ for every $1\le N\le v$.
For $p=2$, $N=2^j$ and $3e>4N^2$, its $j+1$ marks attain the upper
bound in Theorem~\ref{short-windows:thm:frobenius-pattern}.
For $4\le N\le p$ with $3e>4N^2$, the maximum over these affine sets
and their windows is exactly three.
\end{proposition}

\begin{proof}
\href{https://doi.org/10.1016/0012-365X(90)90215-4}{Cohen's
prescribed-trace theorem} supplies an element $\theta$ of order
$q^3-1$ in $\F_{q^3}$ with trace zero over $\F_q$ for every $q\ne4$.
Its projective class generates the cyclic group of order $v$. The
trace of $\theta^{p^j}$ equals the $p^j$-th power of its trace, so the
Singer set with this generator and trace coefficient one contains
every power of $p$ in $[1,N]$. The count follows. The powers-of-two
example also appears in the
\href{https://itsdavis.com/solved-conjectures/docs/erdos-kruckeberg-research/}{research
note on the Erd\H{o}s--Kr\"uckeberg conjecture}.

For the final assertion, the trace-zero primitive $\theta$ has cubic
minimal polynomial with zero quadratic coefficient. Consequently
$1,\theta,\theta^3$ lie in the two-dimensional space spanned by
$1,\theta$. Choose a nonzero trace coefficient annihilating this
space, using nondegeneracy of the trace pairing. The marks $0,1,3$
then lie together in a length-four window, giving the lower bound of
three. Theorem~\ref{short-windows:thm:frobenius-pattern} gives the matching upper
bound.
\end{proof}

The existence for sufficiently large $q$ also has a character proof.
Let $D\subseteq\Z/v\Z$ be the trace-zero Singer set in the exponent
coordinate of a fixed projective generator, and let $U$ count its
unit exponents. The primitive-element indicator in a cyclic group gives
\[
 U=\frac{\varphi(v)}v\sum_{d\mid v}\frac{\mu(d)}{\varphi(d)}
       \sum_{\mathrm{ord}(\chi)=d}\ \sum_{i\in D}\chi(i)
 \ \ge\ \frac{\varphi(v)}v
       \bigl(q+1-(2^{\omega(v)}-1)\sqrt q\bigr).
\]
Indeed the squared modulus of each nonprincipal character sum equals
$|D|+\sum_{h\ne0}\chi(h)=q$. There are $\varphi(d)$ characters of
order $d$ and $2^{\omega(v)}-1$ nontrivial squarefree divisors.
Since $2^{\omega(v)}=v^{o(1)}$, this lower bound is positive for
sufficiently large $q$.

\subsection{Short windows in large characteristic}

\begin{theorem}\label{short-windows:thm:large-characteristic-window}
Let $K$ be a field of prime characteristic $p$. Suppose that
$x,y,x/y\in K^*$ have multiplicative orders greater than $N\ge2$,
and that $a,b\in K^*$. If $\log p>12000 N^2$, then any interval of
$N$ consecutive integers contains at most $61$ solutions of
$a x^n+b y^n=1$.
\end{theorem}

\begin{proof}
If such a window contains $62$ solutions, shift by the smallest one,
absorbing its powers into the coefficients. Choose a set $S$ of $62$
shifted exponents in $[0,N-1]$ containing $0$. Write its three smallest
members in increasing order as $0,d,s$.
For $n\in S\setminus\{0,d\}$ put
\[
 F_n=(1-Y^d)X^n+(X^d-1)Y^n-(X^d-Y^d)\in\mathbb Z[X,Y].
\]
At $(x,y)$ these polynomials vanish because the coefficients of the
shifted equation are $(1-y^d)/(x^d-y^d)$ and
$(x^d-1)/(x^d-y^d)$. Define
\[
 g=XY(X^d-1)(Y^d-1)(X^d-Y^d)(X^s-1)(X^{s-d}-1).
\]
Our order assumptions imply $g(x,y)\ne0$.

Over $\mathbb C$, the polynomial $g$ vanishes on the common zeros of all
$F_n$. Otherwise, evaluating at a common zero $(z,w)$ with $g(z,w)\ne0$
would yield nonzero $\lambda,\mu$ satisfying
$\lambda z^n+\mu w^n=1$ for each $n\in S$. When at least one of $z,w$
has infinite order, the bound is $61$ by
\href{https://webspace.science.uu.nl/~beuke106/s-units.pdf}{Beukers and
Schlickewei, Theorem~1.2}. When $z,w$ are roots of unity, each
$\lambda z^n$ belongs to the intersection of the circles with centres
$0,1$ and radii $|\lambda|,|\mu|$, respectively. There are at most two
such complex numbers. But the factors of $g$ make $1,z^d,z^s$ pairwise
distinct.

To control the exceptional primes, let $\mathcal A$ be the union of the
supports of the $60$ polynomials $F_n$ and of $g$, together with
$(0,0),(1,0),(0,1)$. Each $F_n$ has at most six monomials with sum of
absolute coefficients at most six. For $g$, both bounds are at most $32$
by its five binomial factors. Thus $|\mathcal A|\le395$, and every
monomial involved has degree at most $5N$, since
$\deg g=2+2d+2s\le5N$.

The map $(X,Y)\mapsto (X^i Y^j)_{(i,j)\in\mathcal A\setminus\{(0,0)\}}$
identifies the affine plane with a closed monomial graph $V$ in
$\mathbb A^m$, $m\le394$: two of its coordinates are $X,Y$ themselves.
Its degree is at most $(5N)^2$, by pulling back two general affine
hyperplanes and applying B\'ezout in the plane. Its canonical height
in the sense of D'Andrea, Krick and Sombra is zero. Indeed its
projective closure is a toric variety fixed by each coordinatewise power
map, and canonical height scales by the power on an invariant variety
(equivalently, its torsion points are Zariski dense).

On $V$, all $F_n$ and $g$ are restrictions of integral affine linear
forms of logarithmic heights at most $\log 6$ and $\log32$, respectively.
Apply the \href{https://doi.org/10.24033/asens.2196}{arithmetic strong
Nullstellensatz of D'Andrea, Krick and Sombra, Theorem~0.2}, with
dimension $r=2$, $60$ input equations, and all degrees equal to one.
It gives $\alpha\in\mathbb Z\setminus\{0\}$, an integer $\mu\ge1$ and
integral polynomials $H_n$ such that, after substitution of the monomial
coordinates, $\alpha g^\mu=\sum_n H_n F_n$ identically in
$\mathbb Z[X,Y]$. The theorem gives
\[
 \log|\alpha|
 \le 2(5N)^2
 \left(\tfrac32\log32+3\log6+29\log400+9\log58\right)
 <12000N^2 .
\]
Reducing at $(x,y)$ shows that $p\mid\alpha$, contradicting the
assumed bound on $p$.
\end{proof}

\subsubsection{A bound in terms of the residue field}

\begin{lemma}\label{short-windows:lem:vertical-point-window}
Let $P$ be a closed point of $\mathbb A^2_{\mathbb F_p}$, with residue
degree $f$. Suppose that $P$ is a common zero of polynomials
$F_i\in\mathbb Z[X,Y]$ of degree at most $D\ge1$ and sum of absolute
coefficients at most $L\ge1$. Let $g\in\mathbb Z[X,Y]$ satisfy
$g(P)\ne0$ and vanish at every complex common zero. If $P$ is isolated
in the common zero locus in characteristic $p$, then
\[
 f\log p\le3D^2\log L .
\]
Without the isolation assumption one still has $\log p\le3D^2\log L$.
\end{lemma}

\begin{proof}
Homogenize each $F_i$ to its own degree in $\mathbb P^2_{\mathbb Z}$.
For an integral projective arithmetic subvariety $Z$ write $h_T(Z)$ for
its height under the usual integral model of $\mathcal O(1)$ and the
smooth semipositive metric with denominator
$(\sum_{j=0}^2|z_j|^{2T})^{1/(2T)}$ in complex homogeneous coordinates,
where $T\ge1$ is an integer.
For vertical $Z$ in characteristic $\ell$, this height is
$\deg_{\mathbb F_\ell}(Z)\log\ell$.
For a homogeneous integral form $F$ of degree $d$ and coefficient sum in
absolute value at most $L$, the arithmetic section formula gives
\[
 h_T(\operatorname{div}(F|_Z))
 \le d\,h_T(Z)+\deg(Z_{\mathbb Q})\log L
\]
if $F$ does not vanish identically on $Z$. The divisor on the left
includes its vertical components. Indeed the archimedean term added
to $d\,h_T(Z)$ is the integral of $\log\|F\|_T$, bounded above by
$\log L$ times the degree. For a vertical $Z$ the displayed formula
is the geometric degree formula with $\deg(Z_{\mathbb Q})=0$.
See \href{https://doi.org/10.4064/aa-73-3-215-248}{Evertse, Lemma~6,
equations (3.4)--(3.5)} for the section formula and the vertical terms.

Each effective cycle has nonnegative height under this metric. For
horizontal cycles this follows by induction, intersecting an integral
component with a coordinate section which does not vanish identically:
its sup norm is at most one, and the induction ends at vertical
closed points. The coordinatewise $T$th power map is finite of degree
$T^2$, and its pullback of the Fubini--Study metric on $\mathcal O(1)$
is the $T$th tensor power of the metric just used. The projection formula
therefore gives $h_T(\mathbb P^2_{\mathbb Z})
=h_{\rm FS}(\mathbb P^2_{\mathbb Z})/T$.

Starting with $Z=\mathbb P^2_{\mathbb Z}$, choose an $F_i$ which does not
vanish identically on $Z$, intersect, and retain one irreducible
component containing $P$. Such a choice is always possible on a
horizontal component through $P$: its generic fibre meets the affine
open $g\ne0$ because the entire component is irreducible and contains
$P$ in that open. A horizontal component on which all $F_i$ vanish
would therefore give a complex common zero with $g\ne0$.
If $P$ is isolated in its fibre, the choice is likewise possible on
every positive-dimensional vertical component through $P$.
We arrive at $P$ in three cuts. Without isolation, stop at the first
vertical component encountered, which takes at most three cuts.

After $j$ cuts the generic degree is at most $D^j$ by geometric
B\'ezout. All summands in each divisor have nonnegative heights,
so the height of the retained component is at most
\[
 D^j h_{\rm FS}(\mathbb P^2_{\mathbb Z})/T+jD^{j-1}\log L .
\]
Every vertical component through $P$ has height at least $\log p$,
and $h_T(P)=f\log p$. Let $T$ tend to infinity.
\end{proof}

In the setting of Theorem~\ref{short-windows:thm:large-characteristic-window}, take
$S$ to consist of all the solutions in the shifted window. If
$|S|\ge62$, then $g$ and the $F_n$ have the same characteristic-zero
vanishing property as before. Each $F_n$ has degree at most $2N$ and
coefficient sum in absolute value at most six. Thus a closed point
$(x,y)$ with $f\log p>12(\log6)N^2$ lies on a positive-dimensional
component common to all the $F_n$ in characteristic $p$. For arbitrary
$K$ the large-characteristic threshold itself can be sharpened to
$\log p>12(\log6)N^2$: if the polynomials have a point over $K$ on
$g\ne0$, the same nonempty open affine scheme of finite type over
$\mathbb F_p$ also has a closed point.

\subsection{A range that cannot supply excess points}

\begin{corollary}\label{short-windows:cor:range}
There are absolute $c>0$ and $N_0$ such that, for every prime power $q$,
\[
 N_0\le N\le c\log q\qquad\Longrightarrow\qquad
 W_q(N)\le\sqrt N .
\]
\end{corollary}

\begin{proof}
Use natural logarithms and put
$W=\lfloor\sqrt{\log q/(8\log 6)}\rfloor$.
We may suppose $W\ge2$. Consider a block of length $L\le W$.
If it has at least $62$ marks, Lemma~\ref{short-windows:lem:vertical-point-window}
places the point $(x,y)$ on a curve common to all its equations:
its residue degree is $3e$ and $3\log q>12(\log6)L^2$.
On that curve the proof of Proposition~\ref{short-windows:prop:kp} covers the marks
by at most one torsion index and $J=31\cdot19^2$ families of the form
$c_0+c_1p^j$, with a singleton allowed. This gives $O(1+\log L)$ marks,
including when there are at most $61$. In particular it proves the
corollary for $N\le W$ and sufficiently large $N$.

Now let $N>W$ and partition the window into $B=\lceil N/W\rceil$
disjoint consecutive blocks of length at most $W$. If a block has at
least $m>\max(61,3J+1)$ marks, some family has
$r\ge(m-1)/J$ members, with exponents $j_1<\cdots<j_r$.
The absolute difference $d$ of its first two members satisfies
\[
 1\le d\le W p^{-(r-2)}\le 4W\,2^{-(m-1)/J}.
\]
Indeed the ratio of the full span to $d$ is at least
$p^{j_r-j_2}\ge p^{r-2}$. The differences $d$ chosen in different
blocks are distinct positive integers: their pairs are disjoint and
the whole window is Sidon. Here $N<v$, as holds throughout the claimed
range for large $N$. Consequently the number of blocks with at least
$m$ marks is bounded by
$\min\{B,4W\,2^{-(m-1)/J}\}$ above the stated threshold.
Summing these counts over $m$ gives
\[
 W_q(N)\ll B\bigl(1+\log^+(W/B)\bigr),\qquad
 \log^+t=\max(0,\log t).
\]
To see this, sum the bound $B$ up to
$\max(3J+62,\,\lceil J\log_2^+(4W/B)\rceil+2)$ and then sum the
geometric tail, with $\log_2^+t=\max(0,\log_2 t)$.
Since $BW/2\le N$ and $B\le2N/W$, the ratio of this bound to
$\sqrt N$ is $O(\sqrt{B/W}\,(1+\log^+(W/B)))$.
It tends uniformly to zero as the upper bound on $N/W^2$ tends
to zero. For all sufficiently large $q$ one has
$W^2\ge\log q/(32\log6)$. Choosing $c$ small and then $N_0$ large
proves the statement.
\end{proof}

The bound concerns the actual affine images of the classical Singer
construction. The unrestricted extremal number $h(N)$ maximizes over
every integer Sidon set. Even within the Singer family the corollary
leaves windows between logarithmic and polynomial scales as well as
cuts close to the full period. For a related obstruction to extending
arbitrary finite Sidon patterns to perfect difference sets, see
\href{https://arxiv.org/abs/2510.19804}{Alexeev and Mixon}.

For Bose--Chowla sets the same logarithmic exclusion holds, with an
adjustment to the absolute $c$. To see this, choose a primitive element
$\theta$ of $\F_{q^2}$ and $\gamma\in\F_{q^2}\setminus\F_q$.
The affine images are described by $\beta\theta^n\in\gamma+\F_q$,
allowing any unit power as generator. After subtracting the element
from its $q$th power, the equation has the form $ax^n+by^n=1$,
where $x=\theta$, $y=\theta^q$, and $a,b\ne0$ since
$\gamma^q-\gamma\ne0$. The two coordinates have order $q^2-1$,
their ratio has order $q+1$, and $x$ has degree $2e$ over $\F_p$.
The exponents form a modular Sidon set: equality of two sums gives
$(\gamma+r)(\gamma+s)=(\gamma+t)(\gamma+u)$ with $r,s,t,u\in\F_q$,
forcing $r+s=t+u$ and $rs=tu$. Apply
Lemma~\ref{short-windows:lem:vertical-point-window} with
$W=\lfloor\sqrt{\log q/(12\log 6)}\rfloor$. For sufficiently large
$N$ in the asserted range all blocks have length less than $q+1$.
The common-curve argument and the count of distinct short differences in
the proof of Corollary~\ref{short-windows:cor:range} now apply verbatim.

\subsection{The Ruzsa construction in polynomial-length intervals}

For an odd prime $p$ and a primitive root $g$, Ruzsa's cyclic Sidon
set in $\Z/(p(p-1))$ consists of the residues $z$ satisfying
$z=g^z\bmod p$. In a unit multiple and translate, membership of the
index $j$ means $u j+v=g^{uj+v}\bmod p$, for some unit $u$ modulo
$p(p-1)$ and some $v$. After moving the origin to the start of a
window and dividing by $u\bmod p$, this takes the form
\begin{equation}\label{short-windows:eq:ruzsa-line}
             n+t=a b^n\pmod p,\qquad 0\le n<H,\qquad ab\ne0.
\end{equation}
Here $b=g^u$ has order $p-1$. The local estimate below works for
arbitrary nonzero $a,b$.

\begin{theorem}\label{short-windows:thm:ruzsa-short}
If $p>6H^5$, the number of solutions of \eqref{short-windows:eq:ruzsa-line} is
at most $C_\eta H^{1/3+\eta}$ for every $\eta>0$, uniformly in
$p,a,b,t$. Consequently, for every $\delta>0$, the number of marks
in any length-$N$ window of an affine Ruzsa set is $o_\delta(\sqrt N)$
as $N\to\infty$, uniformly for $N\le p^{4/15-\delta}$.
\end{theorem}

\begin{proof}
Write $E$ for the marks in a block. Two triples from $E$ with the
same integer sum $s$ have equal products $\prod_i(n_i+t)$ modulo $p$,
since each product equals $a^3 b^s$. Let $U$ and $V$ be the
differences of the second and third elementary symmetric functions of
their integer coordinates. Expanding gives $Ut+V=0\bmod p$, with
$|U|\le3H^2$ and $|V|\le H^3$. For unequal multisets, $U\ne0$:
otherwise $p>H^3$ forces $V=0$, and the monic cubics with these
triples as roots coincide. If there is no such unequal pair,
$\binom{|E|+2}{3}\le 3H$, which suffices.

Fix one unequal pair and its $(U,V)$. For every other equal-sum pair
with differences $(U',V')$, the integer $UV'-VU'$ is divisible by $p$
and has magnitude at most $6H^5<p$. It is therefore zero. Substitution
of the rational number $-V/U$ now gives equality of the corresponding
products over $\mathbb Q$. Thus, at each fixed sum $s$, the signed
integer product $\prod_i(Un_i-V)$ is constant for all its triples.
Each factor is nonzero because it equals $U(n_i+t)\bmod p$, and its
absolute value is at most $4H^3$. An integer of magnitude at most
$64H^9$ has $O_\eta(H^\eta)$ ordered factorizations into three
nonzero signed integers, by the usual divisor bound, with $\eta>0$
arbitrarily small. Each factor determines its index uniquely.
Summing over the at most $3H$ choices of $s$ proves the local estimate.

For the full window put $H=\min(N,\lfloor(p/7)^{1/5}\rfloor)$ and
partition into at most $1+N/H$ blocks. When $H=N$ the assertion
follows with $\eta<1/6$. Otherwise the ratio to $\sqrt N$ is
$O_\eta(\sqrt N\,p^{-2/15+\eta/5})$. It tends to zero in the
stated range by choosing $\eta$ sufficiently small in terms of
$\delta$.
\end{proof}

\href{https://www.impan.pl/en/publishing-house/journals-and-series/acta-arithmetica/all/193/3/113447/product-of-subsets-of-small-intervals-and-points-on-exponential-curves-modulo-a-prime}{D\'iaz,
Garaev and Hern\'andez} study the two-variable box problem
$x=ab^y\bmod p$. Their introduction records a cube-root bound when
$H<p^{3/20}$. In \eqref{short-windows:eq:ruzsa-line} the index also gives the
linear factor. Equal sums therefore cancel the quadratic coefficient
in the difference of two cubic products. This cancellation is used
in the range $6H^5<p$ above.

\subsubsection{A larger range for almost all primes}

\begin{lemma}\label{short-windows:lem:four-ruzsa}
To each pattern $0<d<s<t<H$ there corresponds a nonzero integer $R$
with $\log|R|\ll H\log(2H)$. Whenever $p>H$ and a translate of
$\{0,d,s,t\}$ is contained in the solutions of \eqref{short-windows:eq:ruzsa-line}
(with unrestricted integer exponents), one has $p\mid R$.
\end{lemma}

\begin{proof}
Shift the first hit to zero. The new coefficient in front of $b^n$
is nonzero, and subtraction of the equations at $0,d$ shows that
$b^d\ne1$ modulo $p$. For $j=s,t$ one obtains $F_j(b)=0$ with
\[
 F_j(Z)=d(Z^j-1)-j(Z^d-1).
\]
We describe the common complex roots. If $z^d\ne1$, write
$c=(z^d-1)/d$. Then $z^j=1+cj$ holds at $j=0,d,s,t$.
The root $z=0$ is impossible because $F_s(0)=s-d$.
For $|z|\ne1$ the real function $|z|^{2u}-|1+cu|^2$ would
have four distinct real zeros although its third derivative never
vanishes. For $|z|=1$ the equation reduces to a nonzero quadratic
in $u$, also impossible. The remaining roots therefore satisfy
$z^d=z^s=z^t=1$, or $z^g=1$ for $g=\gcd(d,s,t)$.
At each such root $F_j'=0$ and $F_j''=dj(j-d)z^{-2}\ne0$.

Consequently the integral polynomials $P_j=F_j/(Z^g-1)^2$,
$j=s,t$, are coprime over $\mathbb Q$. Take their nonzero resultant
for $R$. Since $b^d\ne1$, they still have the common root $b\bmod p$,
so $p\mid R$. To bound it, expand
$(1-Z^g)^{-2}=\sum_{i\ge0}(i+1)Z^{ig}$. The coefficients of each
$P_j$ have magnitude at most $2H(H+1)$, because $\deg P_j<H$ and
the coefficient sum in absolute value of $F_j$ is at most $2H$.
The Sylvester determinant has at most $2H$ rows of Euclidean norm
$O(H^{5/2})$. Hadamard's inequality gives the claim, also when
one of the quotients is constant.
\end{proof}

\begin{theorem}\label{short-windows:thm:ruzsa-density}
Fix $0<\eta\le1$ and $0<\delta<2/3$. There is $N_\eta$ such that,
apart from $O_{\eta,\delta}(X^{1-3\delta/2})$ primes $p\in[X,2X]$,
every affine Ruzsa window with $N_\eta\le N\le p^{2/3-\delta}$
contains fewer than $\eta\sqrt N$ marks. The exceptional set has
relative density zero among the primes.
\end{theorem}

\begin{proof}
First fix a dyadic length range $Y\le N<2Y$, with $Y$ sufficiently
large in terms of $\eta$. Write $H=\lceil16\sqrt Y/\eta\rceil$.
In the range at issue $p>H$ for large $X$. Split a window into at
most $1+2Y/H$ disjoint blocks of length at most $H$.
If it has $K\ge\eta\sqrt N$ marks, the number of four-element
subsets contained in these blocks is at least
\[
 K-3(1+2Y/H)\ \ge\ \tfrac12\eta\sqrt Y ,
\]
since a block of $j$ marks has at least $j-3$ four-element subsets.
After subtracting the smallest member, all these patterns are
distinct: two identical normalized patterns would repeat their first
positive difference at two distinct pairs in the Sidon set.
By Lemma~\ref{short-windows:lem:four-ruzsa}, each pattern so obtained contributes
a factor $p$ to its own resultant.

There are at most $H^3$ possible normalized patterns; the sum of
the logarithms of their absolute resultants is $O(H^4\log(2H))$.
Count each exceptional prime once for this dyadic range, choosing one
witness window at that prime. Unique factorization now bounds their
number by
\[
 O_\eta\!\left(\frac{H^4\log(2H)}{\sqrt Y\log X}\right)
 =O_\eta(Y^{3/2}).
\]
Sum this geometric bound over dyadic $Y\le(2X)^{2/3-\delta}$.
The prime number theorem gives the asserted relative density.
\end{proof}

The same counting argument gives a polynomial range for Singer and
Bose--Chowla windows for almost all characteristics. Fix
$0<\delta<1/31$ and $0<\eta\le1$. Apart from
$O_{\eta,\delta}(X^{1-31\delta}/\log X)$ primes $p\in[X,2X]$, all
windows with sufficiently large $N\le p^{1/31-\delta}$ contain
fewer than $\eta\sqrt N$ marks, simultaneously for all powers $q=p^e$
and all affine images of either construction. In fact each normalized
pattern of $62$ hits in $[0,H)$ gives a nonzero integer $\alpha$ with
$\log|\alpha|\le12000H^2$ divisible by any admissible $p$, by the
Nullstellensatz identity in Theorem~\ref{short-windows:thm:large-characteristic-window}.
For Bose--Chowla the ratio order $q+1$ exceeds $H$ in this range.
There are at most $H^{61}$ patterns. Use
$H=\lceil256\sqrt Y/\eta\rceil$ in the preceding proof; a block
of $j$ marks gives at least $j-61$ patterns. The dyadic exceptional
count is now $O_\eta(H^{63}/(\sqrt Y\log X))
=O_\eta(Y^{31}/\log X)$, as asserted.
\section*{Research disclosure and materials}
The work was developed with AI assistance in MathLab under the direction
of Chengyi Fang. Proofs, source and any computational materials used in
the results are associated with the versioned MathLab release.


\begingroup\small\begin{thebibliography}{99}
\bibitem{problem} T. F. Bloom (ed.), \emph{Erd\H{o}s Problem \#30}.
\url{https://www.erdosproblems.com/30}.
\bibitem{hou-zhao} J. Hou and H. Zhao, \emph{An improved upper bound for
finite Sidon sets via vector-valued smoothing}, preprint, v3, 2026.
\href{https://arxiv.org/abs/2607.01169v3}{arXiv:2607.01169v3}.
\bibitem{umaru} N. Umaru, \emph{An exact closed-form upper bound for finite
Sidon sets}, Lean verification and paper, 2026.
\href{https://doi.org/10.5281/zenodo.24852846}{doi:10.5281/zenodo.24852846}.
\bibitem{difference-moments:green} B. Green, \emph{100 open problems}, Problems 31--32.
\href{https://people.maths.ox.ac.uk/greenbj/papers/open-problems.pdf}{Author's text}.
\bibitem{difference-moments:cot} D. Carter, K. O'Bryant and T. Tao,
\emph{On the diameter and distribution of Sidon sets}, 2026.
\href{https://arxiv.org/abs/2610.36207}{arXiv:2610.36207}.
\bibitem{difference-moments:bhp} R. C. Baker, G. Harman and J. Pintz,
\emph{The difference between consecutive primes, II},
Proc. London Math. Soc. 83 (2001), 532--562.
\href{https://doi.org/10.1112/plms/83.3.532}{Published article}.
\bibitem{difference-moments:cg-hom} D. Conlon and W. T. Gowers,
\emph{Freiman homomorphisms on sparse random sets},
Q. J. Math. 68 (2017), 275--300.
\href{https://arxiv.org/abs/1603.01734}{Author's preprint}.
\bibitem{singer-windows:singer} J. Singer, A theorem in finite projective geometry and
some applications to number theory, \emph{Trans. Amer. Math. Soc.} 43
(1938), 377--385. \href{https://doi.org/10.2307/1990067}{Journal article}.
\bibitem{singer-windows:cilleruelo} J. Cilleruelo, Combinatorial problems in finite
fields and Sidon sets. \href{https://arxiv.org/abs/1003.3576}{arXiv:1003.3576}.
\bibitem{singer-windows:ruzsa} I. Z. Ruzsa, Sidon sets from Erd\H os and Tur\'an to
yesterday, \emph{J. London Math. Soc.} (2026).
\href{https://doi.org/10.1112/jlms.70702}{Journal article}.
\bibitem{singer-windows:li} R. Li, Large value estimates for Dirichlet polynomials and
trilinear sums over short intervals, v2, November 2026.
\href{https://arxiv.org/html/2610.18923v2}{arXiv:2610.18923, Theorem 3}.
\bibitem{singer-windows:lialmost} R. Li, \emph{Primes in almost all short intervals III},
November 2026.
\href{https://www.cambridge.org/engage/coe/article-details/6ab6dc334770e67d9232ce45}{Preprint, Theorem 1.1}.
\bibitem{cuts:ac}
D. Altman and Z. Chase, \emph{On the smallest gap in a sequence with
Poisson pair correlations}, Combin. Probab. Comput. 34 (2025), 283--297.
\href{https://doi.org/10.1017/S0963548324000361}{doi:10.1017/S0963548324000361}.
\bibitem{cuts:singer-cut}
J. Singer, \emph{A theorem in finite projective geometry and some applications
to number theory}, Trans. Amer. Math. Soc. 43 (1938), 377--385.
\href{https://doi.org/10.1090/S0002-9947-1938-1501951-4}{doi:10.1090/S0002-9947-1938-1501951-4}.
\bibitem{cuts:cil}
J. Cilleruelo, \emph{Gaps in dense Sidon sets}, Integers 0 (2000), A11.
\href{https://matematicas.uam.es/~franciscojavier.cilleruelo/Papers/gap.pdf}{Author's manuscript}.
\bibitem{cuts:mo}
T. Banakh and Lucia, \emph{Large gaps in Singer's difference sets},
MathOverflow (2017).
\href{https://mathoverflow.net/questions/265085/large-gaps-in-singers-difference-sets}{Question and answer}.
\end{thebibliography}\endgroup
\end{document}